\documentclass[11pt,a4paper]{article}
\usepackage[margin=23mm,top=24mm,bottom=23mm,headheight=15pt,headsep=9mm,footskip=11mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,booktabs,xcolor,microtype,fancyhdr}
\usepackage[colorlinks=true,urlcolor=teal,linkcolor=teal,pdftitle={Prime coverage across two time scales},pdfauthor={Tuomas Peronvuo}]{hyperref}
\definecolor{ink}{HTML}{142E43}
\definecolor{sea}{HTML}{006856}
\definecolor{muted}{HTML}{465E70}
\definecolor{pale}{HTML}{ECF5F2}
\newcommand{\heading}[1]{\par{\sffamily\bfseries\fontsize{22}{25}\selectfont\color{ink}#1\par}\vspace{2pt}}
\newcommand{\topic}[1]{\par\vspace{4pt}{\sffamily\bfseries\large\color{sea}#1\par}\nobreak}
\newcommand{\flag}[1]{\par\smallskip\begingroup\setlength{\fboxsep}{9pt}\colorbox{pale}{\parbox{\dimexpr\linewidth-2\fboxsep\relax}{\color{ink}#1}}\par\endgroup\smallskip}
\newcommand{\E}{\mathbb E}\newcommand{\PP}{\mathbb P}\newcommand{\Pois}{\operatorname{Pois}}
\newcommand{\ind}{\mathbf 1}

\begin{document}

\newcommand{\av}{\mathop{\rm av}}
\newcommand{\Fair}{\mathrm{fair}}
\newcommand{\err}{\mathcal E}
\newcommand{\diam}{\mathcal P}

\newcommand{\F}{\mathsf F}
\newcommand{\calP}{\mathcal P}
\newcommand{\calA}{\mathcal A}
\newcommand{\calE}{\mathcal E}
\newcommand{\calB}{\mathcal B}
\newcommand{\var}{\operatorname{Var}}
\newcommand{\Bin}{\operatorname{Bin}}
\newcommand{\Rho}{\mathcal R}
\newcommand{\dlt}{\Delta}
\newcommand{\captn}[1]{{\sffamily\small\color{muted}#1\par}}
\newcommand{\expt}{\mathbb E}

\heading{Prime coverage across two time scales}
\captn{Distinct rows, chronological columns and the contribution from sparse cells}
\medskip
Let $Y=h^{C+o(1)}$ for fixed $C>2$, equivalently $h=Y^{a+o(1)}$
with $C=1/a$. Sample an ordered uniform injection of $h$ primes
$p_i$ from $(Y,2Y]$. Read the primes $\ell_j\equiv17\pmod{32}$
outside that interval in increasing order. Column $j$ is the sign word
$((\ell_j/p_i))_{1\le i\le h}$. Write $n=2^h$, $L=\log h$, $m=T/n$,
$N_y$ for the count of word $y$ in the first $T$ columns, $U(T)$ for
the number absent and $T_*$ for the first time none are absent.
Logarithms use base $e$ unless indicated otherwise.

\topic{Results for the cubic pool}
Take $Y=h^{3+o(1)}$. The following statements concern the actual prime
table. Times specified by a real expression are rounded down.
\flag{\textbf{Early counts.} At $T=3n\log h$,
\[
   \E\left|\frac{U(T)}{nh^{-3}}-1\right|\to0 .
\]
The same relative accuracy holds simultaneously for the counts of
words seen $k$ times, $0\le k\le m/100$, with prediction $ne^{-m}m^k/k!$.
At the later time $3.22\,n\log h$, at least $nh^{-5.18}$ words are
still absent with probability tending to one.}

\flag{\textbf{At $T=n(\log n+x)$ for fixed $x$.} For each fixed
$0<u\le\sqrt{6.15}$ the fraction of labels satisfying
$N_y\le m-u\sqrt{m\log h}$ is $h^{-u^2/2+o_{\PP}(1)}$.
For any fixed relative deviation $\omega>0$, the fraction satisfying
$|N_y-m|\ge\omega m$ is at most $\exp(-\rho L^2)$ with probability
tending to one for every $\rho<3/(2\log2)$. This latter bound holds
simultaneously for all projections, using their own means.}

\topic{What these estimates leave open}
The first range still has $m$ of order $\log h$. At the proposed
completion time $m$ has order $h$, and even $n\exp(-\rho L^2)$ diverges.
The last pages isolate the residual contribution of extremely sparse
parents and the signed change from using the final prime rows.
The Poisson limit for $U(T)$ and Gumbel limit for $T_*$ remain open.

\captn{Tuomas Peronvuo \quad / \quad General $C>2$ throughout.
The replay includes the preceding note with the arithmetic estimates.}

\newpage
\heading{An entropy bound for a family of faces}
Use the notation of \emph{Missing words in the prime sign table} (the
preceding note). Thus $n=2^h$, $L=\log h$, $Y=h^{C+o(1)}$, $C>2$,
and $1\le T/n\le h^{O(1)}$. All logarithms and entropies use base $e$.
Take $d=h-O(L)$ distinct random prime rows and a uniform independent label
$y$ on them. We first use the reduced pool of the preceding note, which omits
one row prime if there is a possible exceptional support. The columns are
unchanged. Put $a=T2^{-d}=h^{u+o(1)}$ for fixed $u>0$.

\flag{\textbf{Deviation bound.} Let $0<w\le u$, and
$\Delta=h^{(u+w)/2+o(1)}$. For each fixed $\rho<wC/(2\log 2)$ the count
$X_y$ obeys
\[
             \PP(|X_y-a|\ge\Delta)\le \exp(-\rho L^2)
\]
for all sufficiently large $h$ on the reduced pool.}

\topic{A simultaneous event}
Fix a set $F$ of $b=\theta L+O(1)$ row slots, $\theta>0$ fixed. For
$J\subseteq F$, let $\calA_J$ be the column positions matching $y$ on the
$d-|J|$ complementary slots. Write $M_J=|\calA_J|$. For $Q\subseteq J$ put
\[
        Z_J(Q)=\sum_{i\in\calA_J}\prod_{j\in Q}(\ell_i/p_j).
\]
Fix positive constants $\beta,B$. Let $E$ be the event that for every
nonempty $J\subseteq F$, $M_J>0$ and for every nonempty $Q\subseteq J$,
\[
 \frac{|Z_J(Q)|}{M_J}\ \ge\
                 \max\{h^{-B},\,h^{\beta/2}/\sqrt{M_J}\}. \tag{F1}
\]
We will show
\[
          \limsup_{h\to\infty}L^{-2}\log\PP(E)\le -\theta C/2 . \tag{F2}
\]
Only the permutation symmetry of this event and (F1) for one sufficiently
large fixed block size $|Q|$ will be needed. That fixed size can depend on
the desired strict rate.

The principle is to condition on success and measure the remaining uncertainty
in the next row. If many candidate primes still have small conditional
probability, independent draws from their distribution are unlikely to pass
a block test. Dependence can increase that probability, but the sum of the
relative entropies measuring this dependence is only $O(L)$. This uses the
symmetry under reordering the row slots in $F$.

\newpage
\heading{Parity vectors on the available primes}
Fix an order on $F$. Expose the signed rows $(p_j,y_j)$ off $F$ and in
its first $t$ slots. Write $J$ for the remaining slots, $M=M_J$ and
$\calA=\calA_J$. The $N=h^{C+o(1)}$ unused candidate primes form a set
$\calP_t$. For an even subset $I$ of the positions in $\calA$ set
\[
           v_I(p)=\prod_{i\in I}(\ell_i/p),\qquad p\in\calP_t .
\]
Fix $0<\epsilon<C/2$ and an even integer $r\ge2$.
For any fixed $A>0$, with unconditioned failure probability
$O_A(e^{-AL^2})$, simultaneously at every prefix and for distinct even
$I,I'$ of size at most $r$,
\[
 \left|N^{-1}\sum_{p\in\calP_t}v_I(p)v_{I'}(p)\right|
                \le h^{-C/2+\epsilon/4}. \tag{F3}
\]

\topic{Proof of the estimate}
It suffices to treat the mean of $v_D$ for $D=I\mathbin{\triangle} I'$
of even size $2\le q\le 2r$. We use (A2) and Appendix C of the preceding
note. The required arithmetic input is that all such hit tuples are regular
except with probability $n^{-\zeta+o(1)}$ for some $\zeta>0$. Also, after
summing over regular ordered hit tuples and averaging over the exposed rows
and labels, the sign array on $f=O(L)$ extra distinct primes has the fair
comparison for each atom, with a free uniform flip per extra prime.
The factor for an atom is $(T2^{-(d-|J|)})^q\,2^{-fq}$ up to relative error
$O_{A'}(e^{-A'L^2})$ for each fixed $A'>0$.

Take $s=\lceil K L\rceil$ with $K$ fixed. Sum the $2s$th powers of the
empirical means over regular ordered hit tuples. Expand by $2s$ independent
draws with replacement from $\calP_t$ and group the draws by equality of
primes. Given this partition, the distinct representatives are a uniform
injection. Every product is invariant under the free flips since $q$ is even.
In the fair array a singleton class contributes mean zero. Otherwise the
partition has at most $s$ classes and probability at most $N^{-s}$.
There are at most $(2s)^{2s}$ partitions. Thus the expectation of the sum is
at most
\[
 (T2^{-(d-|J|)})^q (2s)^{2s}N^{-s}+O_{A'}(e^{-A'L^2}).
\]
The atom errors may be made this small by increasing the input precision.
Markov's inequality at the $2s$th power of $h^{-C/2+\epsilon/4}$ gives a
saving $\exp(-[K\epsilon/2+o(1)]L^2)$ in the first term. Choose $K$ and then
$A'$ sufficiently large, and sum over the finitely many $q$ and $O(L)$ prefixes.
This proves (F3) before conditioning on $E$.

\newpage
\heading{A test for a spread distribution}
At a prefix satisfying (F3), suppose $\nu$ is any probability measure on
$\calP_t$ with
\[
                \max_p\nu(p)\le D_0 h^{-C/2-\epsilon}
\]
for fixed $D_0$. The measure may depend on the entire exposed history.
For independent draws $q_1,\ldots,q_g$ from $\nu$, including repetitions, set
\[
           V=M^{-1}\sum_{i\in\calA}\prod_{j=1}^g(\ell_i/q_j)
\]
when $M>0$. We claim that for $r$ and then $g$ sufficiently large and fixed,
\[
 \PP_{\nu^{\otimes g}}\big\{|V|\ge
             \max(h^{-B},h^{\beta/2}/\sqrt M)\big\}\le h^{-1}. \tag{F4}
\]

\topic{Counting the biased parity vectors}
Give $\calP_t$ uniform probability measure and put $f=N\nu$, so
$\|f\|_2^2\le D_0Nh^{-C/2-\epsilon}$. For each even support $I$ of size
at most $r$ the bias is $\langle f,v_I\rangle$. Suppose $R$ such vectors
have absolute bias at least $h^{-\epsilon/4}$. Their Gram matrix has largest
eigenvalue at most $1+(R-1)h^{-C/2+\epsilon/4}$ by (F3), for $R>0$.
Hence
\[
 R h^{-\epsilon/2}
 \le \big(1+R h^{-C/2+\epsilon/4}\big)D_0 N h^{-C/2-\epsilon}.
\]
The coefficient of $R$ on the right is $h^{-3\epsilon/4+o(1)}$, so
$R\le h^{C/2}$ eventually. The empty support can be included.

\topic{The independent block}
In the expansion of $\E V^r$, each ordered $r$-tuple of positions contributes
the $g$th power of the bias indexed by its odd-multiplicity support, divided by
$M^r$. A given support arises at most $O_r(M^{r/2})$ times. Indeed, reserve
one occurrence of each element of the support and pair the remaining indices
by equal position. It follows that
\[
       \E V^r\le O_r(h^{C/2}M^{-r/2})+h^{-\epsilon g/4}.
\]
Using the two parts of the threshold separately in Markov's inequality gives
\[
 O_r(h^{C/2-\beta r/2})+h^{Br-\epsilon g/4}.
\]
Take $r>(C+4)/\beta$ even and $g>4(Br+2)/\epsilon$. The bound (F4) holds
uniformly in $M$. No independence between different positions of a
single prime row was used in this step.

\newpage
\heading{The entropy lost on conditioning}
Prove (F2) along any subsequence with $\PP(E)\ge e^{-K_0L^2}$ for a fixed
$K_0>\theta C/2$. Smaller probabilities already suffice. Under the law
conditioned on $E$, (F3) thus holds with probability $1-o(1)$ simultaneously
at all prefixes. Write $O$ for the signed rows outside $F$ and $X_1,\ldots,X_b$
for the ordered signed rows within $F$. Conditional on $O$ and $E$, the
$X_i$ are exchangeable, since (F1) ranges over all subsets and is unchanged
by simultaneous permutation of primes and target bits.

All entropies on this page refer to the law conditioned on $E$. Define
$\mathcal H_t=(O,X_1,\ldots,X_t)$ and
$H_t=H(X_{t+1}\mid\mathcal H_t)$, $0\le t<b$. Given a history let $\pi_t$
be the conditional next-row law. For $0\le t\le b-g$ let $D_t$ denote
the relative entropy of the conditional joint law of the next $g$ signed rows
against $\pi_t^{\otimes g}$. Each of its marginals is $\pi_t$ by exchangeability.
The chain rule gives
\[
 \E D_t=\sum_{i=0}^{g-1}(H_t-H_{t+i}),\qquad
 \sum_{t=0}^{b-g}\E D_t\le \binom g2\log(2P)=O_g(L), \tag{F5}
\]
where $P$ is the reduced pool size. The second bound follows by telescoping
each difference, using $0\le H_t\le\log(2P)$.

\topic{Where the entropy loss is forced}
Fix $0<\delta<1$. Call an atom of $\pi_t$ light if its mass is at most
$h^{-C/2-\epsilon}$. Suppose the total light mass is at least $\delta$ and
$j=b-t$ is sufficiently large in terms of $g,\delta$. The next $g$ rows are all
light with conditional probability at least $\delta^g/2$. Indeed, given the
number $R$ of light rows among the $j$ remaining ones, the probability is
$(R)_g/(j)_g$. This differs from $(R/j)^g$ by at most $\binom g2/j$ by
sampling with and without replacement. Now use Jensen and $\E(R/j\mid
\mathcal H_t)\ge\delta$.

Under this joint law the next $g$ rows also pass (F1) for the current $J$
with probability one. In the product law, conditional on all being light,
their prime components are independent with each prime assigned mass at most
$2\delta^{-1}h^{-C/2-\epsilon}$. At a prefix satisfying (F3), the probability
of the intersection of these two events under the product law is therefore
at most $h^{-1}$ by (F4). Projecting relative entropy onto this binary event
gives
\[
                    D_t\ge (\delta^g/2)L-\log 2.
\]
Thus (F5) bounds the expected number of such prefixes by a constant depending
on $g,\delta,C$. The bounded number of last slots and the negligible
exceptions to (F3) affect only $o(b)$ prefixes in expectation.

\newpage
\heading{From the face estimate to the count}
Outside these exceptional prefixes the light mass is below $\delta$. There
are at most $h^{C/2+\epsilon}$ other atoms. Splitting the entropy of $\pi_t$
by the light indicator gives
\[
 H(\pi_t)\le\log2+(C/2+\epsilon)L+\delta\log(2P).
\]
At exceptional prefixes use $\log(2P)$. Consequently, under the conditioned law,
\[
 H(X_1,\ldots,X_b\mid O)=\sum_{t=0}^{b-1}H_t
       \le bL(C/2+\epsilon+\delta C+o(1)).
\]
Under the original reduced law given $O$, these signed rows are uniform on
$2^b(P-d+b)_b$ outcomes. The relative entropy of the conditioned law of all
rows and bits against the original one equals $-\log\PP(E)$. Dropping the
nonnegative contribution from the outside law, we obtain
\[
  -\log\PP(E)\ge
  \log\big(2^b(P-d+b)_b\big)-H(X_1,\ldots,X_b\mid O)
  \ge bL(C/2-\epsilon-\delta C-o(1)).
\]
Let $\epsilon,\delta$ decrease to zero after $h\to\infty$. This proves (F2).

\topic{Applying the preceding note's packing argument}
Take $0<z_*<w$. Sections 2--3 of the preceding note, equations (3)--(4),
give the following implication up to probability $O_A(e^{-AL^2})$ for
arbitrary fixed $A$. If $|X_y-a|\ge\Delta$, there is a choice from a
polynomial-size deterministic list of shifted roots $y^S$ and coordinate
sets $F$ of size $z_* L/\log2+O(1)$ such that, for every $J\subseteq F$,
the sum over the face rooted at $y^S$ of centered counts with any Walsh
signs is $D_*+o(|D_*|)$. Here $D_*=X_{y^S}-a\ge-a$ and
$|D_*|\ge\Delta h^{-o(1)}$. The list arises by packing faces with bounded
pairwise intersection, controlling the centered sums at large distances
by mixed moments, and maximizing a weighted deviation among nearby roots.

For nonempty $J$, put $\mu=2^{|J|}a$. Thus $M_J=\mu+D_*+o(|D_*|)\ge\mu/3$
and $|Z_J(Q)|=(1+o(1))|D_*|$ for each nonempty $Q\subseteq J$, since a
constant count cancels from every nontrivial Walsh sum. As $M_J\ll\mu+|D_*|$,
\[
 \frac{|Z_J(Q)|^2}{M_J}\ge h^{w-z_*-o(1)},\qquad
 \frac{|Z_J(Q)|}{M_J}\ge h^{-(u-w)/2-z_*-o(1)} .
\]
These imply (F1) for any $0<\beta<w-z_*$ and $B>(u-w)/2+z_*$.
For each fixed entry of the list the shifted label is uniform, so (F2) and
a union bound give every exponent below $z_*C/(2\log 2)$. Sending $z_*$
up to $w$ proves the deviation bound.

\newpage
\heading{Between the two time scales}
There is no need to assume a fixed positive exponent of $h$ for a fixed
relative deviation. Assume instead $a/L\to\infty$ and $a\le h^{O(1)}$. Put
$V_0=\log(a/L)$, so $V_0\to\infty$ and $V_0=O(L)$. For every fixed
$\omega>0$ and $\rho<C/(2\log 2)$, on the reduced pool,
\[
   \PP(|X_y-a|\ge\omega a)\le \exp(-\rho L V_0).
\]
Here are the changes needed when $V_0$ grows arbitrarily slowly.

\topic{A shorter face}
Fix $0<\lambda<1$ and pack faces of size
$b=\lfloor(1-\lambda)V_0/\log 2\rfloor$. Use the construction (3)--(4)
of the preceding note with $\Delta=\omega a$. In its proof take the
threshold for the average of the $K$th powers to be
$e^{V_0}(2^ba)^{K/2}$, where $K$ is fixed even and
$K\lambda/2>2+\log_2 3$. For fixed packing parameter $D$ the greedy family
still has size $h^{D+o(1)}$. The centered average at the largest even order
$l\le \sigma L/K$, $0<\sigma<(C-1)/\log2$, has norm at most
$h^{-D/2+o(1)}(2^ba)^{K/2}$ by the same mixed moment calculation.
The comparison mean is $O_K((2^ba)^{K/2})$. Hence increasing $D$ makes the
exception $O_A(e^{-AL^2})$ for arbitrary fixed $A$. The fraction failing
any pattern is at most
\[
 O_K(3^b e^{V_0} b^{3DK}(2^b/a)^{K/2})=o(1),
\]
since $a/2^b\ge L e^{\lambda V_0}$. The shifted root has
$|D_*|\ge\omega a\, b^{-2D}$. Thus for the resulting $b-O(1)$ slots, (F1)
holds with right side replaced by
$\max\{e^{-2V_0},\sqrt{L e^{\lambda V_0/2}/M_J}\}$.
Indeed $M_J\ll 2^b a+|D_*|$ and powers of $b$ cost $e^{o(V_0)}$.

\topic{A higher moment}
Fix $K_1$ large and take $r$ the least even integer at least $K_1 L/V_0$.
Then $2r=o(L)$, and (F3) still holds since the arithmetic input allows these
degrees, the main factor for $q\le2r$ costs $\exp(O(r\log(2^b a)))=
\exp(o(L^2))$, and there are only $O(L)$ degrees. For $M\ge r$ a support
of size $k$ occurs at most $r^k(rM)^{(r-k)/2}\le(rM)^{r/2}$ times by reserving
its $k$ elements and pairing the rest. Here $M\ge a/3\ge r$ on success.
The Gram estimate is unchanged. The two terms in (F4)'s Markov bound become
\[
 h^{C/2}\left(\frac{r}{L e^{\lambda V_0/2}}\right)^{r/2}
                +e^{2V_0r}h^{-\epsilon g/4}.
\]
The first is at most $h^{C/2-K_1\lambda/4}$ eventually. Since $V_0r=O(L)$,
choose $K_1$ and then a fixed $g$ to make the sum at most $h^{-1}$.
The entropy argument applies unchanged with the new threshold and the size
lower bound included in the symmetric event. Its $O(1)$ exceptional prefixes
are $o(b)$, and the polynomial list of shifts costs $e^{O(L)}=e^{o(LV_0)}$.
This gives every rate below $(1-\lambda)C/(2\log 2)$. Let $\lambda\downarrow0$.

\newpage
\heading{All times and all projections}
For the original list, the preceding entropy bound has a consequence
simultaneously for labels on \emph{every} subset of the rows. The subset
can be chosen after inspection. Fix $K>0$, $m_-/L\to\infty$ with
$m_-\le h^K$, $\omega>0$ and $0<\rho<C/(2\log2)$.

\flag{With probability tending to one, for all integer $T$ with
$m_-\le m=T/n\le h^K$ and every subset of $h-k$ rows, the fraction
of its labels $z$ with
\[
          |M_z-2^k m|\ge\omega\,2^k m
\]
is at most $\exp\{-\rho L\log(m/L)\}$. In particular at
$m=\log n+x+O(1/n)$ the fraction is at most $\exp(-\rho L^2)$
for every fixed $\rho<C/(2\log2)$.}

\topic{A convex bound independent of the projection}
First fix the time and work on the reduced pool. Let $X$ be the count of
a uniform full label and $X^*$ its clipped version from (1) of the
preceding note. For fixed $0<\epsilon<1$ put
$\phi(v)=(|v-1|-\epsilon/2)_+$. The first moment in (1) and the exact
mean $\E X=m$ imply
$\E (X-X^*)/m=O_A(e^{-AL^2})$ for each fixed $A$.
All fixed positive integral moments of $X^*/m$ are bounded by (1).
By the Lipschitz bound and H\"older's inequality, for each fixed integer $j>1$,
\[
 \E\phi(X/m)\ll_j
   \PP(|X-m|\ge\epsilon m/2)^{1-1/j}+O_A(e^{-AL^2}).
\]
Here the clipping threshold exceeds $2m$ for large $h$.
Choose a rate strictly between $\rho$ and $C/(2\log2)$ in the previous
bound and then choose $j$ sufficiently large. Markov's inequality for the
average over the full labels gives the desired bound at deviation $\epsilon$
with a strict margin in the rate. Indeed every projected normalized count
is the average of its whole fiber of normalized counts. By Jensen, in any
projection the exceptional fraction is at most $2/\epsilon$ times this
same full average of $\phi$.

\topic{Uniformity over the clock}
Take $\epsilon$ and a fixed geometric grid ratio $1+\delta$ sufficiently
small in terms of $\omega$. Use the rounded grid of $O_K(L)$ times
including the endpoints. All strict rate margins are uniform by the
subsequence criterion. The total failure probability tends to zero by the
remaining exponential margin and the cost $O_K(L)h^{1-C+o(1)}$ to restore
the omitted primes, even if they differ at different times.
Between grid points, a label good at both endpoints is good at deviation
$\omega$ by monotonicity. The factor two and the $O(1)$ difference of
the logs are absorbed by the margin since $\log(m_-/L)\to\infty$.
At the proposed completion time $\log(m/L)\sim L$, so another strict
choice of rate proves the last assertion.

\newpage
\heading{A lower bound from a weighted Gram matrix}
The question here is whether the chronological list still misses words at a
later multiple of $n\log h$. We keep a small fraction of cells through six
successive rows. In four of the steps, orthogonality across the unused primes
allows the cells to be chosen after observing the preceding rows.

\flag{\textbf{Cover-time bound.} Set
\[
  \alpha=\min\{(C-1)/2,C/3\},\qquad \Lambda=\alpha L,\qquad
  T=\lfloor 3.22\, n\Lambda\rfloor .
\]
Then $\PP\{U(T)\ge n\exp(-5.18\Lambda)\}\to1$.
In particular, for $Y=h^{3+o(1)}$ the cover time exceeds $3.22\,n\log h$
with probability tending to one.}

\topic{Parameters and eligibility}
Use the reduced pool and estimates (1), (A2) and Appendices C--E of
\emph{Missing words in the prime sign table}, referred to below as
\emph{Holes}. We may test up to $s_0=\lfloor2.8852\Lambda\rfloor$ positions
since $2.8852\alpha\log 2<C-1$. There are $P=h^{C+o(1)}$ unused candidate
primes after each exposure and $3\alpha\le C$.

At level $i$ there are $h-i$ observed rows. Each label $y$ has a set of
positions $\mathcal A_y$ and count $M_y=|\mathcal A_y|$ of nominal mean
$\mu_i=2^i T/n=a_i\Lambda+o(1)$, where $a_i=2^i\cdot3.22$.
Put $B=\Lambda^{2/3}$. A label at level $i\ge1$ is eligible when
$|M_y-t_i\Lambda|\le(7-i)B$. At level zero eligibility means emptiness.
Write $F_i$ for the fraction eligible among all labels at that level.
\begin{center}\small
\renewcommand{\arraystretch}{1.12}
\begin{tabular}{@{}rrrrrrr@{}}
\toprule
$i$ & 1 & 2 & 3 & 4 & 5 & 6\\\midrule
$t_i$ & 1.4425 & 5.4846 & 15.02 & 37.325 & 85.73 & 187.88\\
$j_i$ & -- & .32761 & .2784 & .359 & .36 & .36\\
\bottomrule
\end{tabular}\end{center}
For $t_0=0$ put $\theta_i=t_{i-1}/t_i$,
$I(t;a)=a-t+t\log(t/a)$ with $I(0;a)=a$, and set
\[
 c_i= I(t_{i-1};t_i/2)+I(t_i-t_{i-1};t_i/2),\qquad
 R_6=I(t_6;a_6),\qquad R_{i-1}=R_i+c_i .
\]
We prove $F_i\ge e^{-(R_i+\epsilon)\Lambda}$ with probability tending to
one, for every fixed $\epsilon>0$. At the start,
$4(\sqrt{a_6}-\sqrt{t_6})^2<1.683$. The Charlier comparison of
\emph{Holes}, Section 8, applied to one and two independent labels gives
convergence in mean square to one of the empirical average of
$e^{(a_6-t_6)\Lambda}(t_6/a_6)^{M_y}$ restricted to the eligible band.
On that band its maximum is $e^{(R_6+o(1))\Lambda}$. This proves the
initial lower bound.

\newpage
\heading{Orthogonality over all parent labels}
Fix $i\in\{3,4,5,6\}$ and abbreviate $a=a_i$, $t=t_i$, $j=j_i$,
$\mu=\mu_i$. For even $\ell\ge2$ through $2\lfloor j\Lambda\rfloor+2$ define
\[
 Z_{\ell,p}(y)=\sum_{\substack{S\subseteq\mathcal A_y\\ |S|=\ell}}
                      \prod_{v\in S}(\ell_v/p),
\]
where $\ell_v$ is the column prime at position $v$. Let
\[
 D=\max\{0,\lfloor\min(.30\Lambda,.72\Lambda-\ell)\rfloor\},\qquad
 H_D(x)=\sqrt{D!/\mu^D}\,[v^D]e^{\mu v}(1-v)^x.
\]
Use the matrix with entries $Z_{\ell,p}(y)H_D(M_y-\ell)$, setting an entry
to zero when $M_y>B_*=\lceil e^{h/L^2}\rceil$. Denote its rows by $V_p$,
using the inner product $\langle V,W\rangle=\av_y V(y)W(y)$.

\topic{The Gram estimate}
With probability $1-O_A(e^{-AL^2})$ for each fixed $A>0$, simultaneously
for these degrees and every real weight $w$ on the labels,
\[
    \av_{p\ \mathrm{unused}}|\langle w,V_p\rangle|^2
       \le \frac{2}{P}\frac{\mu^\ell}{\ell!}\,\av_y w(y)^2 .
    \tag{G1}
\]
More generally (G1) holds for a prefix of $h-O(L)$ rows with nominal
mean $1\le\mu\le h^{O(1)}$, for all positive even $\ell$ and integers $D\ge0$
with $4(\ell+D)\le s$, where $s$ is any admissible order in Section 1 of
\emph{Holes}. In particular $D=0$ gives the unweighted estimate. 

Indeed for one uniform unused prime $p$, or two distinct such primes $p,p'$,
the mean square error of
$\langle V_p,V_{p'}\rangle$ from $\ind_{p=p'}\mu^\ell/\ell!$ is
$O_A(e^{-AL^2})$ for each fixed $A>0$. The expectation includes the prefix
rows. Expand the first and second moments using one and two independent
uniform labels, respectively. Each expansion uses at most $4(\ell+D)$ positions, at most
$2.88\Lambda+8\le s_0$ eventually in the cover-time application. Group repeated
positions within a label before using (A2). Every extra prime occurs evenly
at each label, so that the free group flips do not affect any monomial.
The polynomials, changes of basis and choices of coincidences cost at most
$\exp(O(L^2))$.

For clarity, first restrict the resulting distinct tuples to regular ones.
On histories with an irregular tuple or duplicate labels the clipped products
cost at most $\exp(O(L^2))B_*^{O(L)}=n^{o(1)}$, while the probability is
$n^{-\zeta+o(1)}$ for some $\zeta>0$. Removing the clipping and these
restrictions from the regular sums costs $O_A(e^{-AL^2})$ by the regular
extension estimate in Appendix C, since all signs have modulus one.
This gives the comparison with independent Poisson cells and independent
fair signs for each distinct prime.

Off the diagonal the fair mean vanishes. On the diagonal, for $X\sim\Pois(\mu)$
the comparison mean is
\[
 \E\binom X\ell H_D(X-\ell)^2
    =\frac{\mu^\ell}{\ell!}\E H_D(X)^2=\frac{\mu^\ell}{\ell!}.
\]
The two-label comparison factors. Summing the resulting squared errors over
the $P^2$ entries and $O(L^2)$ degree pairs and using Markov bounds each
Gram error in Frobenius norm by $\mu^\ell/\ell!$ with the claimed probability,
since $\mu^\ell/\ell!\ge e^{-O(L\log L)}$. The operator norm gives (G1).

\newpage
\heading{A polynomial for the next child}
For a parent of eligible size $M$ and a choice of one child, let $X$ count its
matches on the new row. Write $z_v=-1$ on a match and $+1$ otherwise, and
$\theta=\theta_i$. Use the likelihood $f(X)=2^M\theta^X(1-\theta)^{M-X}$.
Keep the Walsh degrees through $J=\lfloor j\Lambda\rfloor$ of $\sqrt f$,
giving a polynomial $P_J$. Define
\[
      A_M(z)=P_J(z)^2\left(1-\frac{(X-\theta M)^2}{B^2}\right).
\]
Since $j>t/2-\sqrt{t_{i-1}(t-t_{i-1})}$, Appendix E of \emph{Holes}
gives $\E_{\Fair} A_M=1+o(1)$, uniformly on the eligible band.
Indeed the tilted centered second moment costs $O(\Lambda)$.
Outside $|X-\theta M|\le B$ the polynomial is nonpositive. Inside,
the child is eligible by the band widths, and the relative estimate (E1)
on the band gives $A_M\le e^{(c_i+o(1))\Lambda}$. Thus a positive average
of this polynomial gives a lower bound for the eligible fraction.

\topic{Coefficients of the square}
For $0\le x\le u$ let $E(u,x)=u\log u-x\log x-(u-x)\log(u-x)$,
using $0\log0=0$. In the expansion of $A_M$ write $b_\ell(M)$ for
the sum of the coefficients at degree $\ell$. All coefficients of that
degree coincide. For $r=\ell/\Lambda$,
\[
 |b_\ell(M)|\le
 \exp\left\{\left[E(j,r/2)+E(t-j,r/2)+o(1)\right]\Lambda\right\}.
 \tag{G2}
\]
Whenever $r$ exceeds $2j$ by $O(1/\Lambda)$, evaluate the continuous
limiting expression at $2j$. The support-pair count in Appendix E gives
(G2) for the square before multiplication. In detail the product of the
normalized symmetric Walsh polynomials of degrees $u,v\le J$ contributes
at most
\[
 \Bigg[\binom ux\binom{M-u}y
              \binom vy\binom{M-v}x\Bigg]^{1/2},
 \qquad x=(\ell+u-v)/2,\qquad y=\ell-x .
\]
Infeasible terms vanish. Joint concavity of $E$ and monotonicity up to $M/2$
bound the logarithm by $E(J,\ell/2)+E(M-J,\ell/2)$.
The normalized coefficients of $P_J$ have absolute value at most one by
Parseval. The factor involving the centered square of the count changes
degree by at most two and has coefficient sum in absolute value $O(1+M^2)$.
Hence it changes only the $o(1)$ in (G2).

\topic{Why even degrees suffice}
Average $A_M$ over both choices of the child. This cancels all odd degrees.
At every remaining positive degree its contribution is
$b_\ell(M) Z_{\ell,p}(y)/\binom M\ell$. The constant term is
$\E_{\Fair}A_M$. This step uses the actual prime shared by all parents.

\newpage
\heading{Bounding the signed average}
For $r\in[0,2j]$ put $d(r)=\min(.30,.72-r)$ and define
\[
 R=\frac{a+.30-t+\sqrt{(a+.30-t)^2-1.20a}}2,\qquad
 G(r)=d(r)\left[1+\log\frac{R^2}{a\,d(r)}\right],
\]
with $G=0$ at $d=0$. In all four cases $.30<(\sqrt a-\sqrt t)^2$.
Section 14 of \emph{Holes} gives the uniform bound on eligible parents
\[
           H_D(M-\ell)^2\ge \exp\{[G(r)+o(1)]\Lambda\}.
\]
Indeed $0\le M-\ell\le(t+o(1))\Lambda$ and the larger root in that recurrence
is decreasing in its degree parameter. At every step the unnormalized
ratio is at least $(R-o(1))\Lambda$. Multiply the ratios and use Stirling
on $D!$. The same bound with $r$ clipped to $2j$ holds for the last two
degrees by continuity.

\topic{Applying the matrix inequality}
Apply (G1) at degree $\ell$ with
\[
 w(y)=\frac{b_\ell(M_y)}{\binom{M_y}{\ell} H_D(M_y-\ell)}
\]
on the eligible band and zero elsewhere. All eligible parents are below
the clipping threshold. Combining the preceding estimates with Stirling,
the mean square over the unused prime of this degree's signed contribution
to the average over all labels is at most
\[
 \frac{F_i}{P} \exp\{[\mathcal B_i(r)-G(r)+o(1)]\Lambda\},
\]
where
\[
 \mathcal B_i(r)=2E(j,r/2)+2E(t-j,r/2)-2E(t,r)+r[1+\log(a/r)] .
\]
Define $K_i=\max_{0\le r\le2j}(\mathcal B_i(r)-G(r))$.
Cauchy--Schwarz over the $O(L)$ degrees preserves this bound with $K_i$
in the exponent. The numerical estimates below give $R_i+K_i<3$.
Since $\log P\ge(3+o(1))\Lambda$, the total mean square is $o(F_i^2)$
on $F_i\ge e^{-(R_i+\epsilon)\Lambda}$ for sufficiently small fixed
$\epsilon>0$.

\topic{Continuing the induction}
The constant terms contribute $(1+o(1))F_i$. Conditional Chebyshev
therefore gives an average at least $F_i/2$ except with vanishing probability,
on the indicated event and the Gram estimate. By the pointwise upper bound
on $A_M$ this yields
\[
               F_{i-1}\ge (F_i/2)e^{-(c_i+o(1))\Lambda}.
\]
This proves the induction for $i=6,5,4,3$, using a smaller error allowance
at the preceding step whenever needed. The weights may depend on the entire
exposed prefix. No conditional independence of different parents is used.

\newpage
\heading{The last two rows and the margins}
For the split at level 2, put $q=1.4425$. Section 9 and Appendices D--E
of \emph{Holes} apply to one or two eligible parents with tilt $\theta_2$,
degree parameter $j_2$ and subset parameter $q$ per parent. Indeed
$2q<2.8852$, the degree threshold is below $.32761$, and the subset cost
$K(t_2,j_2,q)<1.499$. At level 1 use the exact weight
$2^M\ind_{X=0}$. Its paired position cost is $2t_1+o(1)$ and its paired
exponent cost is $2t_1\log2+o(1)<3$.

At level 2 restrict the likelihood $f$ to $|X-\theta_2 M|\le B$.
At both levels the chosen weight is nonnegative, bounded by
$e^{(c_i+o(1))\Lambda}$, and vanishes outside eligible children.
Average it over both children and all labels, setting it to zero
on ineligible parents. Given the prefix its mean over the next prime is
$(1+o(1))F_i$ and its second moment at most $(1+o(1))F_i^2$, up to
additive errors negligible compared with any fixed power of $h^{-1}$
with high probability. These follow from the one- and two-parent
comparisons. The expected exceptional fractions in Appendix D absorb the
polynomial size of each weight by Markov's inequality. Equal parent pairs
have fraction $2^{-(h-i)}$. Since the previous lower bounds give an
inverse polynomial fraction, conditional Chebyshev proves the same
induction step as before. Thus $F_0=U(T)/n$ has lower exponent $R_0<5.18$.
Avoiding the one possibly omitted prime has probability $1-o(1)$ under
the original law, which completes the proof.

\topic{Checking the maxima}
The following are upper bounds. The two right columns give tangent
points for $\mathcal B_i-G$ on $[0,.42]$ and $[.42,2j_i]$ respectively.
\begin{center}\small
\renewcommand{\arraystretch}{1.13}
\begin{tabular}{@{}rrrrrr@{}}
\toprule
$i$ & $R_i$ & $K_i$ & $R_i+K_i$ & left & right\\\midrule
6 & .829 & .568 & 1.397 & .42 & .719999\\
5 & 1.547 & .634 & 2.181 & .42 & .719999\\
4 & 2.265 & .717 & 2.982 & .42 & .717840\\
3 & 2.981 & .009 & 2.990 & .42 & .550420\\
\bottomrule
\end{tabular}\end{center}
On each interval the function is concave. The derivative of $\mathcal B_i$ is
\[
  \log\frac{a(2j-r)(2t-2j-r)}{r(t-r)^2}.
\]
On the right interval add $\log(R^2/(a\,d(r)))$ to this derivative.
Its further derivative contributes $1/d(r)\le1/(2j-r)$, leaving an
upper bound $-1/r+2/(t-r)<0$ for the second derivative of the sum.
Use the left derivative at $.42$ for the first interval. Maximizing the
two tangent lines over their respective intervals proves the listed
bounds. The script \texttt{gram.py} uses rational enclosures throughout.

\newpage
\heading{Relative counts past the single-row budget}
This chapter works in the original prime order. Write $C_k(T)$ for the number
of labels seen exactly $k$ times and $\pi_m(k)=e^{-m}m^k/k!$, where $m=T/n$.

\flag{\textbf{Visit theorem.} Suppose $m\sim 3\alpha L$ for a fixed
$0<\alpha\le\min\{(C-1)/2,C/3,1.9\}$. For every fixed $D>0$,
\[
  \E\max_{0\le k\le m/100}\left|\frac{C_k(T)}{n\pi_m(k)}-1\right|
       =O_D(L^{-D}).
\]
The same conclusion holds with the maximum also taken over all integer $T$
such that $m/(3L)$ lies in a fixed closed subinterval of the indicated range.}

Here $m$ can exceed the number of positions tested by the arithmetic comparison.
We use two different devices. For splits with many positions we estimate the
weighted average directly by (G1). In the last split we use a nearby mean, just
small enough for an exact test. A polynomial lower bound shows that the resulting
weight on the neighboring cells has average very close to one, even when the
central word has unusually few visits.

\topic{Notation for this proof}
Put $\Lambda=m/3$, $B=\Lambda^{2/3}$, $Q=1.4425$, $s_0=\lfloor2.8852\Lambda\rfloor$.
The position and exponent budgets in \emph{Holes}, Section 9, are $2.8852$ and
$3$ per unit $\Lambda$, since $2.8852\alpha\log2<C-1$ and $3\alpha\le C$.
We use the reduced pool up to the final transfer.
Write $\err$ for a nonnegative error, allowed to change between occurrences, that
is $O_D(L^{-D})$ for every fixed $D$. It absorbs polynomial factors in $L$
and fixed positive powers of earlier errors.

At level $i$ there are $h-i$ observed rows. The nominal mean of a label count is
$a_i\Lambda$ with $a_i=3\cdot2^i$. Use the following centers and split degrees.
\begin{center}\small
\renewcommand{\arraystretch}{1.13}
\begin{tabular}{@{}rrrrr@{}}
\toprule
$i$ & $a_i$ & $t_i$ & $w_i=t_{i+1}-t_i$ & $j_i$\\\midrule
0 & 3 & 0 & 1.4425 & --\\
1 & 6 & 1.4425 & 4.0421 & exact\\
2 & 12 & 5.4846 & 10.1654 & .32761\\
3 & 24 & 15.65 & 23.05 & .359\\
4 & 48 & 38.7 & -- & .359\\\bottomrule
\end{tabular}
\end{center}
For $t>0$ and any fixed $c>0$ put
\[
 f_{a,t}(x)=e^{(a-t)\Lambda}(t/a)^x,\quad
 F_{a,t,c}(x)=f_{a,t}(x)\ind_{\{|x-t\Lambda|\le cB\}}.
\]
At positive levels take $V_i=F_{a_i,t_i,c}$ and $W_i=F_{a_i,w_i,c}$ when defined.
Let $R_{i,c}$ be the average of $V_i$ over that level's labels. The objective at
each positive level is $\E|R_{i,c}-1|\le\err$ for every fixed $c>0$.

\newpage
\heading{Two comparisons used in the induction}
Recall the estimates in \emph{Holes}, Sections 8, 9 and 15. Write
$d(a,t)=(\sqrt a-\sqrt t)^2$. Products of Poisson band weights on distinct
shifts of a uniform label have mean $1+O(\err)$ when the sum of their
$2d(a,t)$ is strictly below $2.8852$. This also holds for two independent
labels. A band maximum is bounded by $e^{(I(t;a)+o(1))\Lambda}$.

For a split of $M$ positions with $X$ matches to the selected child,
$\mathcal B_{M,p}(X)=2^Mp^X(1-p)^{M-X}$ has restricted mean $1+O(\err)$
on $|X-pM|\le cB$ and upper mean $1+O(\err)$ inside
$|X-pM|\le\epsilon\Lambda$ for sufficiently small fixed $\epsilon$.
The latter estimate holds for two simultaneous splits on disjoint parents as
well. As in \emph{Holes}, the estimates are conditional outside exceptional
histories with negligible contribution to the unconditioned average of the
restricted weights. The test parameters $t=M/\Lambda,j,q$ must obey
\[
   t(1/2-\sqrt{p(1-p)})<j<q/2,\quad q\le t,
   \qquad \sum q<2.8852,\qquad \sum K(t,j,q)<3 ,
\]
where $K$ is the exponent in \emph{Holes}, Section 9. An exact test of
$X=k$ uses $2^M\ind_{X=k}/\binom Mk$, costing $t,t\log2$. All budgets
below have fixed slack. The comparisons use fixed higher even moments to
obtain $\err$, as detailed in Section 15 of that note.

\topic{A single direction}
At level $i-1$, let $X,Y$ count two labels differing in one bit. Average
$V_{i-1}(X)W_{i-1}(Y)$ over labels, including both bit choices, to obtain $Q_j$
for direction $j$. For $i\ge2$ the untruncated product equals
\[
 f_{a_i,t_i}(M)\,\mathcal B_{M,t_{i-1}/t_i}(X),\qquad M=X+Y.
\]
The child bands imply the parent band of width $2cB$. Conversely a parent
band of width $cB/2$ and a split within $cB/2$ of its tilted mean suffice.
At $i=2$ take $q=Q$ per parent. The split cost is below $1.49904$.
The conditional first moment of $Q_j$ lies between
$(1-O(\err))R_{i,c/2}$ and $(1+O(\err))R_{i,2c}$ up to errors negligible
in $L^1$. The second moment is at most $(1+O(\err))R_{i,2c}^2$ up to
the same type of error. Coincident parents cost $2^{-(h-i)}h^{O(1)}$.
The next prime is common to both parents.

As in \emph{Holes}, Section 15, integrating the conditional squared error on
$R_{i,2c}\le2$ costs at most
$3\E|R_{i,2c}-1|+2\E|R_{i,c/2}-1|+\err$. The complement has probability
at most $\E|R_{i,2c}-1|$. Use
$\E|Q_j-1|=2\E(1-Q_j)_++\E Q_j-1$.
Thus the induction hypothesis implies $\E|Q_j-1|\le\err$.
At $i=1$ the same conclusion will follow by an exact test, specified below.

\newpage
\heading{Averaging a split before testing it}
At $i=3,4$ the two-parent test is too expensive. We instead use the
unweighted form of (G1) with $D=0$. Fix $i$ and use $a=a_i$, $t=t_i$,
$j=j_i$, $p=t_{i-1}/t_i$. For a parent size $M=t\Lambda+O(B)$ let
$P_0$ be the Walsh expansion of $\sqrt{\mathcal B_{M,p}}$ truncated after
degree $\lfloor j\Lambda\rfloor$ as in \emph{Holes}, Appendix E.
The degree threshold is strictly below $j$ at both levels. Put
\[
  W=P_0^2,\qquad
  W_- = W\left(1-\left(\frac{2(X-pM)}{cB}\right)^{2b}\right)
\]
for a fixed large integer $b$. With the parent weights of widths $2cB$ and
$cB/2$ respectively these give upper and lower bounds for the restricted
product, up to multiplicative errors $1+O(e^{-\delta\Lambda})$. For the lower
bound use nonpositivity outside the smaller split band. Inside either relevant
band, $P_0^2$ has exponentially small relative error by the fair binomial mass
estimate in (E1) of \emph{Holes}. The fair means are one up to errors
$O_b(\Lambda^{-b/3})+O(e^{-\delta'\Lambda})$.

\topic{The cost of a parent weight}
Let $G$ denote either polynomial. On the fair cube,
\[
       \E_{\Fair}G^2\le
       \exp\{[2j\log3+o(1)]\Lambda\}.
\]
Indeed $\|P_0\|_4^2\le3^{\lfloor j\Lambda\rfloor}\|P_0\|_2^2$.
Writing a polynomial as $A+zB_1$ in a single fair sign gives
$\E_z(A+zB_1)^4\le(A^2+3B_1^2)^2$. The triangle inequality in $L^2$
and induction give the stated inequality. The additional factor in $W_-$
costs only a polynomial in $\Lambda$.

The average over the two child signs kills odd degrees. By symmetry each
support of size $\ell$ has the same coefficient $c_\ell(M)$, with
$c_\ell(M)^2\binom M\ell\le\E_{\Fair}G^2$. Apply (G1) to the weight
$F_{a,t,c'}(M)c_\ell(M)$, $c'\in\{2c,c/2\}$, for even
$2\le\ell\le2j\Lambda+2b$. Since $8j<2.8852$ the degrees fit.
On the band
\[
 \frac{(a\Lambda)^\ell}{\ell!\binom M\ell}
    \le\left(\frac{a\Lambda}{M-\ell+1}\right)^\ell .
\]
Thus the conditional second moment over the new prime of the average of
all nonconstant terms is at most
\[
 R_{i,c'}P^{-1}\exp\left\{\left[I(t;a)+2j\log\frac{3a}{t-2j}
                         +o(1)\right]\Lambda\right\},
\]
where $P$ counts unused primes. Cauchy--Schwarz over the degrees contributes
only a polynomial. The two exponents in brackets are below $2.788$ and $1.923$.
Since $\E R_{i,c'}=1+O(\err)$ the signed contribution is negligible in $L^1$.
On a failure of (G1) use the polynomial bound in $h$ on the band.
Taking $b$ arbitrarily large, the constant terms and the two bounds give
$\E|Q_j-1|\le\err$ at both levels under the induction hypothesis.

\newpage
\heading{From weighted pairs to individual cells}
For the current child level write $V,W$ for its central and neighbor weights.
For a uniform label let $X$ be its count, $Y_j$ the count at neighbor $j$,
and $D_y=\av_j W(Y_j)$. In each step it suffices to show
\[
 \E V(X)\le1+\err,\qquad
 \E V(X)W(Y_j)W(Y_{j'})\le1+\err\quad(j\ne j'). \tag{V1}
\]
Indeed $\E V D_y=1+O(\err)$ by the preceding estimates for $Q_j$.
The diagonal in $\E VD_y^2$ is at most
$\sup W\,\E VD_y/(h-O(1))$. All the neighbor maxima below are
$\le\exp\{(.525+o(1))\Lambda\}$ and $.525\cdot1.9<1$.
Hence $\E V(D_y-1)^2\le\err$, and Cauchy--Schwarz removes $D_y$ at cost
$\err$ in mean absolute error. In particular only an upper bound on the
unweighted mean is required.

\topic{Levels four through two}
At the starting level four we have $4d(48,38.7)<2.002$. Using two independent
labels gives the required $L^2$ convergence of $R_{4,c}$ with error $\err$.
For (V1) at levels $i=3,2$, direct transfer works since
$2d(a_i,t_i)+4d(a_i,w_i)<2.824$. The Gram bounds give the pair estimates,
so the induction reaches level two.

\topic{The mean at level one}
Here $2d(6,1.4425)>2.8852$. To bound $\E V_1$ choose one neighbor
$Y_j$ without a weight, requiring only $|Y_j-6\Lambda|\le B$.
Except with probability $O_b(h^{-10})$ the proportion of failing neighbors
is $O_b(\Lambda^{-b/3})$ for each fixed $b$. Indeed the average over neighbors
of $(Y_j^*-6\Lambda)^{2b}$ is at most $O_b(\Lambda^b)$ off that exception,
where $*$ denotes clipping as in \emph{Holes}. Use (1) there with the
twentieth moment centered by the Poisson mean. Every surviving term has
at most ten distinct neighbors and the total degree is $40b$.
Clipping does not change membership of the band. The exception is negligible
since $I(1.4425;6)<2.502$ and $2.502\cdot1.9<10$.

With $A=X+Y_j$, the untruncated $f_{6,1.4425}(X)$ equals
$f_{12,7.4425}(A)\mathcal B_{A,1.4425/7.4425}(X)$.
For this single split take $q=2.885$, $j=.7795$. The threshold is below
$.77932$ and the cost is below $2.995$. On the two bands
$A=7.4425\Lambda+O(B)$ and the split differs from its tilted center by $O(B)$.
The parent factor is covered by the Charlier bound. Thus the mean with
the neighbor restriction is at most $1+\err$. Absorbing the small fraction
of lost neighbors proves the first assertion of (V1) at level one.

\newpage
\heading{An exact test for the last split}
Let $0\le k\le .0301\Lambda$. The slight enlargement is for interpolation
in time. Put
\[
 V(X)=\frac{\ind_{X=k}}{\pi_m(k)},\qquad
 W_{q,c}(Y)=\frac{\pi_{q\Lambda}(Y+k)}{\pi_m(Y)}
                    \ind_{\{|Y+k-q\Lambda|\le cB\}} .
\]
For $A=X+Y$ we have exactly
\[
    V(X)W_{q,c}(Y)=F_{6,q,c}(A)
           \frac{2^A}{\binom Ak}\ind_{X=k}, \tag{V2}
\]
taking the right side to be zero for $A<k$. For the pair estimate take
$q=Q$. Two exact tests cost $2Q<2.8852$ positions per unit $\Lambda$
and exponent $2Q\log2<3$. Thus the conditional argument at level one
applies once the level-one induction is complete.

\topic{Two choices of the neighbor mean}
For (V1) at level zero we will need to work with both $q=Q$ and $q=2.88$.
The latter choice is close enough to $3$ to obtain concentration over
neighbors, yet small enough to use (V2) on one parent.
With $\Gamma_k$ the gamma law of shape $k$ and rate one, a unit mass at zero
for $k=0$, the untruncated weight satisfies
\[
       \frac{\pi_{q\Lambda}(Y+k)}{\pi_m(Y)}
       =\int_0^{q\Lambda} f_{3,q-u/\Lambda}(Y)\,d\Gamma_k(u).
 \tag{V3}
\]
The identity follows by integrating the beta density, or directly from
(12) of \emph{Holes}. For $q=Q$ one can bound the band weight from above
by $1+O(\err)$ times the integral restricted to $|u-k|\le K B$, replacing
$f$ there by $F_{3,q-u/\Lambda,c+K}$ for sufficiently large fixed $K$.
Indeed the conditional law of $u/(q\Lambda)$ in the integral is
$\mathrm{Beta}(k,Y+1)$ for $k>0$. On the band the binomial tail bound for
the $k$th order statistic of $Y+k$ uniform points gives omitted relative
mass $O(e^{-c'\Lambda^{1/3}})$. Then $1.411\le q-u/\Lambda\le Q$
eventually, and $\sup W_{Q,c}\le\exp\{(.525+o(1))\Lambda\}$.

For $q=2.88$ and $c=1$ use the other direction. The weight dominates the
integral of $F_{3,q-u/\Lambda,1/2}$ over $|u-k|\le B/2$ within $[0,q\Lambda]$.
Each smaller band lies inside the defining band. This part of the gamma law
has probability $1-O(\err)$ by its fixed even centered moments
$O_b((1+k)^b)$ of order $2b$. Throughout it $2.849\le q-u/\Lambda\le2.88$.

\topic{What remains for the mean}
Averaging (V2) with $q=2.88$, the exact single test and
$2d(6,2.88)<1.14$ give
\[
        \E[V(X)\av_j W_{2.88,1}(Y_j)]=1+O(\err).
\]
We next show the neighboring average cannot fall appreciably below one
often enough to affect the desired upper bound on $\E V$.

\newpage
\heading{Lower concentration for a nearby mean}
Fix $\theta\in[2.849,2.88]$, $\nu=3\Lambda$, $z=1-\sqrt{\theta/3}<.027$,
$J=\lfloor .005\Lambda\rfloor$ and let
\[
 P_0(y)=e^{-\nu z^2/2}\sum_{l=0}^J z^l[v^l]e^{\nu v}(1-v)^y,\qquad
 B_0(y)=P_0(y)^2
        \left[1-\left(\frac{y-\theta\Lambda}{B/2}\right)^{2b}\right].
\]
The degree of the sixteenth power of $B_0$ is within the available
budget since $16\cdot .010<2.8852$. Also $3z^2<.005$.
Section 8 of \emph{Holes} and its higher moment argument give
\[
 B_0(Y^*)\le(1+O(e^{-c'\Lambda})) F_{3,\theta,1/2}(Y),\quad
 \E_{\Pois(\nu)} B_0=1+O_b(\Lambda^{-b/3}).
\]

\topic{The sixteenth moment over neighbors}
For $2\le l\le16$ and $Z\sim\Pois(\nu)$ we claim
\[
 \E|B_0(Z)|^l\le
   \exp\{(3[(1+.027)^{2l}-1-2l\cdot .027]+o(1))\Lambda\}
   \le \exp\{[.1(l-1)+o(1)]\Lambda\}. \tag{V4}
\]
For the first inequality apply Cauchy's coefficient formula on $|v|=z$.
After the factors $z^j$ cancel, $|P_0|$ is bounded by $J+1$ times the
circle average of $|e^{\nu v}(1-v)^Z|$. Use Jensen and the Poisson generating
function. The extra fixed-degree powers of $Z$ cost only polynomials in
$\Lambda$ under the resulting tilt. The exponent divided by $\nu$ is at most
\[
 \max_{-z\le x\le z}\big((1-2x+z^2)^l-1+2lx\big)
           =(1+z)^{2l}-1-2lz .
\]
Convexity puts the maximum at an endpoint, and the difference of the two
values is a sum of nonnegative odd binomial terms. The last bound in (V4)
is checked at the fifteen integer values.

Center $B_0(Y_j^*)$ by its comparison mean. By (1) the sixteenth moment of
their average differs from the independent Poisson comparison by $\err$
with the stronger error $O_A(e^{-AL^2})$ for any fixed $A$. With $v\le8$
distinct indices in a surviving comparison term, (V4) bounds its total
contribution including multiplicities by $h^{-(16-v)(1-.1\alpha)+o(1)}$.
Thus the moment is at most $h^{-6.48+o(1)}$.

For any fixed $D$ choose $b>3D+6$. Markov gives
$\av_j F_{3,\theta,1/2}(Y_j)\ge1-O(L^{-D})$ except with probability
$h^{-6.48+o(1)}$, uniformly for each prescribed $\theta$.
Multiply by $V(X)\le e^{3\Lambda}\le h^{5.7+o(1)}$ and integrate this lower
estimate using (V3). No simultaneous event over $\theta$ is needed.
The preceding page now gives $\E V(X)\le1+\err$, as required.

\newpage
\heading{Two neighbors and a common parent}
We now prove the second bound of (V1) at levels one and zero. Write $X,Y,Z,H$
for the counts at the central word, its two neighbors and the double flip.
Hide direction $j$ and write $A=X+Y$, $B'=Z+H$. Hiding $j'$ also gives
$S=A+B'$. At level one the first two factors combine into
$f_{2a,r}(A)$ times the split with tilt $t/r$, restricted to the child bands.
At level zero use (V2) with $q=Q$ and the exact split at $k$. For the extra
neighbor at level zero it suffices by (V3) and positivity to bound the
expectation for each fixed tilt $w$ in the indicated interval, with any
fixed band width. The parameters are
\begin{center}\small
\renewcommand{\arraystretch}{1.2}
\begin{tabular}{@{}rrrrrrr@{}}
\toprule
level & $a$ & $r$ & $w$ for $Z$ & $b_0$ & $j_S$ & $j_Z$\\\midrule
1 & 6 & 5.4846 & 4.0421 & 11.1 & .495 & .215\\
0 & 3 & 1.4425 & $[1.411,1.4425]$ & 5.3 & .62 & .31\\\bottomrule
\end{tabular}
\end{center}
We have $|A-r\Lambda|=O(B)$. Write $b=B'/\Lambda$, $s'=S/\Lambda$,
$v=a+w$, $s_*=r+v$ and
$K_0=I(r;2a)+I(w;a)$. At the two levels respectively $K_0<2.583$ and
$K_0<3.027$. The mean of the restricted $A$ weight is at most $1+\err$
by direct transfer at level one and the unweighted level-one estimate at
level zero. The first integration is always over row $j$. For $A$ and $B'$
the child bit is common, so the two tests use one group of flips, as in
Section 12 of \emph{Holes}. When needed, integrate row $j'$ only afterwards.

\topic{A bound for every large second parent}
For $b\ge b_0$, take a uniform subset of $\lfloor b_0\Lambda\rfloor$ positions
of $B'$. Independently replace each of its match indicators by a fair bit with
probability $\eta$ chosen so that
\[
           (1-\eta)\frac{w}{b}+\frac{\eta}{2}=\frac{w}{b_0}.
\]
This choice lies in $[0,1]$. If $|Z-w\Lambda|=O(B)$, the resulting count has
mean $w\Lambda+O(B)$ and variance $O(\Lambda)$ by sampling without replacement
and independent replacement. It lies in a fixed enlarged band with probability
at least $1/2$. This gives an upper bound on the original event by twice a
probability over the auxiliary choices.

The arithmetic test still applies. For each fixed subset and set of replaced
coordinates, integrate the replacement bits in the test polynomial before
using Appendix D of \emph{Holes}. This leaves its fair mean unchanged and only
decreases the fair second moment by Jensen. It uses no additional real signs. The masks on the tested positions form a finite family within the allowance of Appendix D, independently of the size of the second parent.
One may then average over the auxiliary choices. This step estimates a test
on the original columns and makes no alteration to the observed table.

\newpage
\heading{The central and outer ranges}
Set $J(t,x)=I(x;t/2)+I(t-x;t/2)$. In the preceding construction take tilt
$w/b_0$ and degree $j_Z$ for the second parent. Its position budget is $Q$
and the exponent cost is below $1.255$ at level one and $1.392$ at level zero.
These fit jointly with the split on $A$, which costs at most $1.49904$ at
level one and $Q\log2+o(1)$ at level zero. Thus the enlarged band and the
normalized split on $A$ have conditional expectation at most
$e^{-[J(b_0,w)+o(1)]\Lambda}$ up to negligible exceptions. Since $J(b_0,w)$
exceeds $.414$ and $.571$ respectively, it beats the respective maximum
costs $I(w;a)<.362$ and $I(w;a)<.525$. Integrating the restricted $A$
weight as above gives an error $\err$ for $b\ge b_0$.

\topic{The middle range}
Take $b<b_0$ and $s'\ge r+b_1$, with $b_1=8.23$ at level one and $b_1=3.71$
at level zero. For the split on $S$ into $A,B'$ take subset parameter $2Q$,
degree $j_S$ and tilt $r/s'$. The $Z$ split uses $Q,j_Z,w/b$.
At level one $s'\le16.59$ eventually, and at level zero $s'\le6.75$.
The thresholds for the first split are below $.491$ and $.609$, respectively,
and the exponent costs below $2.626$ and $2.225$. For the second split the
thresholds are below $.209$ and $.308$, with the cost bounds above.
These follow by checking endpoints, by convexity of $t/2-\sqrt{x(t-x)}$
and monotonicity of $K(t,j,q)$ in $t$. The strict margins absorb $o(1)$ shifts.
They allow the second test at level zero down to $b=2.70-o(1)$ and the first
down to $s'=r+2.70$. The cost of the $S$ split is incurred in a separate row.

Near $s_*$ use fixed tilts $r/s_*$ and $w/v$ in a sufficiently small fixed
neighborhood. The identities
\[
 f_{a,w}(Z)=f_{2a,v}(B')\mathcal B_{B',w/v}(Z),\qquad
 f_{2a,r}(A)f_{2a,v}(B')= f_{4a,s_*}(S)\mathcal B_{S,r/s_*}(A)
\]
give an upper bound $1+\err$ after the two split tests and the local
Charlier majorant for $S$. The latter applies since $d(4a,s_*)<1.44$.
All the intermediate factors on the restricted sets cost fixed powers of
$h$, so exceptions remain negligible.

Off that neighborhood use the moving tilts and the single-value Charlier
bound, since $d(4a,s')<1.44$. At each size pair the exponent up to $o(1)$ is
\[
 K_0-I(s';4a)-J(s',r)-J(s'-r,w)=-I(s'-r-w;a).
\]
It is strictly negative uniformly away from the neighborhood. There are only
$O(L^2)$ size pairs. This finishes the middle range.

\newpage
\heading{The small-size estimates and conclusion}
At level one, $s'\le r+8.23=13.7146$ has probability at most
$e^{-(2.598+o(1))\Lambda}$ by the lower-tail estimate of \emph{Holes},
Section 14, with mean $24\Lambda$ and degree parameter $1.415$.
Retain the normalized split on $A$ and bound the two restricted weights by
their maxima. The cost $K_0<2.583$ leaves a strict saving.

At level zero let $z=s'-r$. In each interval of the table the first saving is
the Charlier estimate with mean $12\Lambda$ applied at the right endpoint
$r+z_{\rm right}$. The degree parameter is $1.44$ except for $1.42$ on the
last line. All displayed savings are rounded down.
\begin{center}\small
\renewcommand{\arraystretch}{1.12}
\begin{tabular}{@{}rrrrr@{}}
\toprule
range of $z$ & Charlier & split of $S$ & split of $B'$ & total lower bound\\\midrule
$z\le2.70$ & 3.084 & 0 & 0 & 3.084\\
$(2.70,3.05]$ & 2.906 & .193 & 0 & 3.099\\
$(3.05,3.26]$ & 2.788 & .294 & .004 & 3.086\\
$(3.26,3.43]$ & 2.684 & .360 & .021 & 3.065\\
$(3.43,3.54]$ & 2.611 & .417 & .043 & 3.071\\
$(3.54,3.62]$ & 2.553 & .455 & .060 & 3.068\\
$(3.62,3.71]$ & 2.480 & .483 & .075 & 3.038\\\bottomrule
\end{tabular}
\end{center}
Keep the exact split on $A$ throughout. On the first line drop the other
restrictions except the size of $S$. On later lines use $J(r+z,r)$ at the
left endpoint for the split of $S$. Starting on the third line also use
$J(z,Q)$ there for $B'$, since $w\le Q$, $z>2Q$ and $b=z+o(1)$.
In each case the indicated rate increases with the size at fixed target.
The two tests on the same row are applied jointly before integrating the
other row. These bounds exceed $K_0<3.027$ and prove (V1).

\topic{Finishing the induction}
The pair estimate and (V1) give the level-one conclusion first, then the
level-zero conclusion by (V2). Summing the latter errors over
$0\le k\le .0301\Lambda$ retains error $\err$. If an exceptional support
exists, it has at least two primes by \emph{Holes}, Appendix A. As in that
note's Section 13, transfer via the two reduced laws. The event that both
specified primes were selected costs $h^{-2(C-1)+o(1)}$ against the bound
$1+e^m$, and $3\alpha<2(C-1)$. This proves the fixed-time assertion.

The bounds are uniform on the stated compact range by taking convergent
subsequences and requesting a higher power of $L^{-1}$. On an integer grid
of mesh at most $2L^{-D-2}$ in $m$, sum the errors over $O(L^{D+3})$ points.
Between consecutive points sandwich the cumulative count through $k$ by
its endpoint counts. Its Poisson comparison has derivative $-n\pi_m(k)$
and is at most $2n\pi_m(k)$ here. Subtract the estimate through $k-1$.
The grid slack $.0301>.03$ accommodates both endpoints. This proves the
uniform assertion, as in Section 19 of \emph{Holes}.

\newpage
\heading{At the proposed completion time}
Return to $T=\lfloor n(\log n+x)\rfloor$, $m=T/n$, $\lambda=e^{-x}$ and $L=\log h$.
Expose $d=h-r$ distinct prime rows, write $q=2^r$, $N=n/q$, and let $M_y$
count positions in cell $y$ on these rows. There are $q$ final words over each
parent cell. Put $\mu=qm$ and
\[
  \mathcal B=\{y:|M_y-(q-1)m|\le \sqrt{\mu}\,L^{1/4}\},\qquad
  \Gamma_C=5.12\min\{(C-1)/2,C/3,6.2\}.
\]
\flag{\textbf{Theorem S.} If $r=O(\log h)$ and
$\limsup m/(qL)\le\Gamma_C$, then in the original prime model
\[
          \sum_{y\in\mathcal B} q(1-1/q)^{M_y}
                   \ \xrightarrow{\ \PP\ }\ \lambda . \tag{S1}
\]
For $C=3$ this allows $r=\lceil\log_2(m/(5.12L))\rceil$. A direct second
moment with two Poisson polynomial approximations allows $m/(qL)$ only
strictly below $2/\log 2$ in that case. The latter argument is also available
for general $C$ strictly below $(C-1)/\log2$.}

The statistic in (S1) depends only on actual prime counts. It equals the
conditional expected number of missing words over the indicated parents if
one finishes the last $r$ rows with independent fair signs at every position.
The calculation leaves open the contribution of the other parents in that
experiment and the effect of using actual prime rows to finish.

\topic{Arithmetic input and strategy}
Use the preceding note \emph{Missing words in the prime sign table},
equations (1) and (A2) and Appendix C, on its reduced pool. Restoring the
original pool changes probabilities by $o(1)$. Through total degree
$\sigma L$ for any fixed $\sigma<(C-1)/\log2$, clipped counts of fixed
distinct shifts of one uniform label or of two independent uniform labels
have independent Poisson polynomial expectations up to $O_D(e^{-DL^2})$
for every $D>0$, for coefficient sizes $\exp(O(L^2))$. The actual label
selection is always independent of the prime rows.

For the proof one may pass to subsequences where $m/(qL)$ converges.
At a positive limiting ratio the parent size is of order $h^2/L$.
Testing all its signs individually would exceed the available degree.
Instead we expand a polynomial in the signs of the whole parent. The
Gram estimate (G1) bounds its signed average over all parents, allowing
weights that depend on the previously exposed rows.

\newpage
\heading{Approximating a small change of mean}
Suppose $\nu=h^{O(1)}$, $\nu\gg h^2/L$, $D>0$ and $D^2/\nu=O(L)$. Define
\[
  f_{\nu,D}(X)=e^D(1-D/\nu)^X,\qquad
  V_{\nu,D,c}(X)=f_{\nu,D}(X)
           \ind_{\{|X-(\nu-D)|\le c\sqrt\nu\, L^{1/4}\}} .
\]
Here and below $c>0$ is fixed. For $X$ of mean $\nu$ use the Charlier square
of Section 8 of the preceding note, with
\[
 z=1-\sqrt{1-D/\nu},\quad d_*=\nu z^2,\quad
 A_j(x)=[v^j]e^{\nu v}(1-v)^x,\quad
 P(x)=e^{-d_*/2}\sum_{j=0}^J z^j A_j(x).
\]
Choose $J=O(L)$ with $J-d_*\gg L$. As there, for $X\sim\Pois(\nu)$,
$\E P^2=1+o(1)$ and $\E(X-\nu+D)^2P^2=O(\nu)$. Indeed the squared
coefficient tail equals $\PP\{\Pois(d_*)>J\}$, exponentially small in $L$.
For the centered bound one can use the tridiagonal recurrence in the
normalized basis, whose diagonal after centering is $D+j$ and whose two
off-diagonal magnitudes are $\sqrt{\nu j}$ and $\sqrt{\nu(j+1)}$.
Thus the squared tail after multiplication costs at most
$O(\nu)\sum_{j>J}(L+j+1)^2\PP(\Pois(d_*)=j)=o(\nu)$.

\topic{A pointwise bound on a lattice with a large mean}
On the band, dividing the norm error by one Poisson mass could lose a
power of $h$. Instead put $R=\sqrt{J/\nu}$. For $v=R e^{i\theta}$,
\[
 \log |e^{\nu v}(1-v)^X|
 \le XR^2/2+(\nu-X)^2/(4X)+O(XR^3)
          =J/2+d_*+o(L).
\]
Expand the logarithm and maximize the resulting quadratic in $\cos\theta$.
Here $d_* = D^2/(4\nu)+o(1)$. Cauchy's bound and $z/R=\sqrt{d_*/J}$
sum the omitted coefficients geometrically. Since $\log\sqrt{f_{\nu,D}(X)}
=d_*+o(L)$, the relative tail is bounded by
\[
 O(1)\exp\{-[J\log(J/d_*)-J+d_*]/2+o(L)\}=o(1).
\]
Thus $P^2=(1+o(1))f_{\nu,D}$ there.

Using the square as majorant and the squared distance to charge its loss
off the band, the expectation of a product of the $V$'s on distinct cells is
$1+o(1)$ whenever the sum of the $2d_*$ has a fixed positive multiple of
$L$ to spare in the degree budget. This uses (1) as in Section 8. Clipping
does not affect the bands. In particular two independent labels give (S1)
directly if $\limsup m/(qL)<(C-1)/\log2$, since $4d_*=m/q+o(1)$ for
$\nu=\mu,D=m$.

\newpage
\heading{Averaging a neighboring cell}
It remains to consider $m/(qL)$ tending to a positive limit at most
$\Gamma_C$. Set $a=.25$ and for $0\le i\le3$ put
\[
 \nu_i=2^i\mu,\qquad D_i=(1+a)^i m,\qquad
 \Lambda_i=\frac{D_i^2}{5.12\nu_i}
       =(.78125)^i\frac{m}{5.12q}.
\]
At level $i$ there are $d-i$ prime rows, and counts have mean $\nu_i$.
Each $\Lambda_i\asymp L$, and degree $2.8852\Lambda_i+O(1)$ is allowed,
since $2.8852\log2<2$. Also $3\Lambda_i\le (C+o(1))L$. We prove by
descent that for every fixed $c>0$
\[
       R_{i,c}=\av_y V_{\nu_i,D_i,c}(X_y)\longrightarrow1
                            \quad\text{in }L^1. \tag{S2}
\]
At level 3 the direct two-label calculation applies since
$5.12(.78125)^{3}<2.45$. Level zero gives (S1), using $ne^{-m}\to\lambda$.

\topic{The cost of removing a neighbor}
Fix $i<3$. Write $\nu,D,\Lambda$ for its parameters, $V=V_{\nu,D,c}$,
$W=V_{\nu,aD,c}$, $X=X_y$, $Y_j=X_{y^j}$ for the neighbor in direction
$j$ and $Q_j=\av_y V(X)W(Y_j)$. For different $j,k$,
\[
       \E V(X)=1+o(1),\quad\E Q_j=1+o(1),\quad
       \E V(X)W(Y_j)W(Y_k)=1+o(1).
\]
The three factors together cost
$[2.56(1+2a^2)+o(1)]\Lambda=(2.88+o(1))\Lambda$ in degree. On its band
$W\le\exp\{[2.56a^2+o(1)]\Lambda\}=o(h)$ since $2.56a^2\cdot6.2<1$.
Consequently, for $Z_y=\av_j W(Y_j)$,
$\E V(X)(Z_y-1)^2=o(1)$ by separating equal and distinct directions.
Cauchy--Schwarz gives $\E|R_{i,c}-\av_j Q_j|=o(1)$.

\topic{A one-sided estimate suffices}
Hide direction $j$, leaving the history $\mathcal H$ of the other prime rows.
We will prove
\[
           \E(Q_j-R_{i+1,2c})_+=o(1). \tag{S3}
\]
Since $\E Q_j\to1$ and $\E R_{i+1,2c}\to1$ by induction,
$\E|Q_j-R_{i+1,2c}|=o(1)$ as well. This gives (S2) by averaging the
directions, whose laws agree. In proving (S3) we use a single hidden prime
shared by every parent, and average the two child orientations within each
parent.

\newpage
\heading{A polynomial on the whole parent}
Set $\nu'=2\nu$, $D'=(1+a)D$, $s_0=\nu'-D'$, and
$p=(\nu-D)/s_0$. With $S=X+Y_j$ we have the exact identity
\[
 f_{\nu,D}(X) f_{\nu,aD}(Y_j)
      = f_{\nu',D'}(S)\, 2^S p^X(1-p)^{S-X}.
\]
The two child bands imply the parent band of width $2c\sqrt{\nu'}L^{1/4}$
and $|X-pS|\le 3c\sqrt{\nu'}L^{1/4}$. Write
\[
 A=(\sqrt{1-p}+\sqrt p)/\sqrt2,\quad
 b=(\sqrt{1-p}-\sqrt p)/\sqrt2,\quad
 J=\lfloor .3602\Lambda\rfloor,\quad \xi=b/A.
\]
Use the polynomial
\[
 P(S,X)= A^{s_0}\sum_{t=0}^J \xi^t [z^t](1-z)^X(1+z)^{S-X}.
\]
The constant prefactor is independent of the observed size $S$. On the parent
band $A^{s_0-S}=1+o(1)$ and
$S b^2=(5.12(1-a)^2/8+o(1))\Lambda=(.36+o(1))\Lambda<J$.
Here $b^2=O(L/\nu)$.

\topic{Relative accuracy and the fair second moment}
Uniformly on the child bands,
$P^2=(1+o(1))2^S p^X(1-p)^{S-X}$. Indeed the infinite expansion with
prefactor $A^S$ is the exact square root. On $|z|=\sqrt{J/S}$ the log
modulus of the generating polynomial is at most
$J/2+(S-2X)^2/(4S)+o(L)=J/2+Sb^2+o(L)$ by the same quadratic estimate
as for the Poisson tilt. The geometric tail argument applies with
$Sb^2$ in place of $d_*$, since $\xi/\sqrt{J/S}=(1+o(1))\sqrt{Sb^2/J}$
and the log square root is $Sb^2+o(L)$ there.

For fair signs put
\[
 \phi(S)=\E_{\Fair}P(S,X)^2
    = A^{2s_0}\sum_{t\le J}\binom St\xi^{2t}
    \le A^{2s_0}(1+\xi^2)^S .
\]
The right side is $1+o(1)$ throughout the parent band.
Moreover $\E_{\Fair}P^4\le 3^{2J}\phi(S)^2$. For completeness, on the
sign cube $\|f\|_4^2\le\sum_I 3^{|I|}\widehat f(I)^2$ by induction.
Write $f=g+z h$ in the last sign. Its fourth moment is at most
$\|g\|_4^4+6\|g\|_4^2\|h\|_4^2+\|h\|_4^4$ by Cauchy--Schwarz.
Taking the square root gives the induction with weights $1,3$.
The coefficient of degree $t$ in the displayed generating polynomial
is an elementary symmetric sum of $t$ distinct signs, so this applies.

\newpage
\heading{Using the full parent in the Gram estimate}
Write $F(S)=V_{\nu',D',2c}(S)$ for the parent weight. Its empirical
average equals $R_+=R_{i+1,2c}$. On its band a Taylor expansion gives
\[
 F(S)\le \exp\{(D')^2/(2\nu')+o(\Lambda)\}
        =\exp\{(2+o(1))\Lambda\}.
\]
Average $P(S,X)^2$ over the two child bits. The odd Walsh degrees disappear.
At degree $\ell>0$ even, denote the common coefficient of each monomial by
$u_\ell(S)$. The contribution at the shared prime $p_*$ is
$u_\ell(S) Z_{\ell,p_*}(y)$ in the notation of (G1), with $y$ now ranging
over the parent labels. Parseval and the preceding fourth moment bound give
\[
       \binom S\ell u_\ell(S)^2\le 3^{2J}\phi(S)^2 .
\]
The two child bands imply the parent band, so the pointwise upper bound
by the square yields
\[
 Q_j\le (1+o(1))\left((1+o(1))R_+
   +\sum_{\substack{2\le\ell\le 2J\\\ell\ {\rm even}}}
           |\av_y F(S_y)u_\ell(S_y)Z_{\ell,p_*}(y)|\right).
\]
Here the constant term was bounded using $\phi(S)\le1+o(1)$ on the band.

\topic{Averaging over the hidden row}
Apply (G1) with Charlier degree zero to each weight $F(S)u_\ell(S)$,
interpreted as zero off the band. This is possible because
$4\ell\le8J\le2.8816\Lambda$. Every parent in the band is below the
clipping threshold. Uniformly for these sizes and degrees,
\[
       \frac{(\nu')^\ell}{\ell!\binom S\ell}=1+o(1)
\]
by $\ell=O(L)$, $|S-\nu'|=O(\sqrt{\nu' L})$ and $\nu'\gg h^2/L$.
Consequently on the good histories of (G1), conditional on $\mathcal H$,
each squared average in the sum has mean over the unused prime bounded by
\[
 h^{-C+o(1)}\,3^{2J}\av_y F(S_y)^2
 \le h^{-C+o(1)}\exp\{(2+.7204\log 3)\Lambda\}R_+.
\]
We have $2+.7204\log 3<2.792<3$ and $3\Lambda\le(C+o(1))L$. Thus the
cost is a negative power of $h$ times $R_+$. Integrate and use
$\E R_+\to1$, then Cauchy--Schwarz and the $O(L)$ degrees. On the exceptional
histories charge just $Q_j$, polynomially bounded on the original child
bands. The failure probability in (G1) absorbs this cost. This proves
(S3), finishing Theorem S.
The argument controls the average over the hidden prime after the
conditional Gram estimate. It needs no assertion for any particular
realization of that prime.

\newpage
\heading{The missing labels of a fair completion}
Given the prefix, give every position an independent uniform suffix in
$\{0,1\}^r$. The events that individual parents have missing suffixes are
conditionally independent. If $w_y=q(1-1/q)^{M_y}$, then the chance that
a given parent has a missing suffix lies in $[w_y-w_y^2/2,w_y]$ by
the first two inclusion--exclusion bounds. The probability of two or more
missing suffixes above that parent is at most $w_y^2/2$.
On $\mathcal B$,
\[
           \max w_y\le n^{-1+o(1)},\qquad \sum w_y=\lambda+o_{\PP}(1).
\]
The first assertion follows from the definition of the band, $q=h^{O(1)}$
and $m/q=O(L)$. The second is (S1). Consequently the conditional count over
these parents tends in total variation, in probability, to $\Pois(\lambda)$.
Indeed one can couple independent Bernoulli variables of means $p_y$
to independent Poisson variables of the same means at total cost
$O(\sum p_y^2)$, by the zero and one probabilities. The estimate uses
no control of what happens outside the band.

\topic{How many rows must remain hidden?}
There is a separate obstruction to comparing the identities of absent
words. Observe only the set of parent labels above which at least one suffix
is missing. Let $\mathcal L_{\rm real}$ denote its conditional law given
the prefix, using actual unused primes. Let $\mathcal L_{\rm iid}$ use
$T$ fresh independent uniform full words, and $\mathcal L_{\rm suffix}$
use the fixed prefix with independent fair suffixes at all positions.

\flag{\textbf{Theorem E.} Suppose $r=O(h/\log h)$ and fix an integer $k\ge1$
such that
\[
              \binom{P-d}{r}=o(N^k),\qquad N=2^d,\qquad d=h-r .
\]
Then for every prefix,
\[
 d_{\rm TV}(\mathcal L_{\rm real},\mathcal L_{\rm iid})
      \ \ge\ \PP\{\Pois(\lambda)\ge k\}-o(1).
\]
The same lower bound holds in probability against $\mathcal L_{\rm suffix}$
if $q/h\to\infty$ or under the hypotheses of Theorem S.
The lower bounds therefore also hold when observing the entire set of
missing words.}

\newpage
\heading{Counting the possible sets}
The real conditional law has support of size at most $\binom{P-d}{r}$,
since reordering the new rows does not change the set of defective parent
labels. For the independent full words the total number of missing words
converges to $\Pois(\lambda)$ by the fixed factorial moments
$(n)_j(1-j/n)^T\to\lambda^j$. The expected number of pairs of missing
words from the same parent is $O(1/N)$. By symmetry any specified set of
$j$ defective parents has probability at most $1/\binom Nj$. Thus for
$k\le j\le K$ with $K$ fixed, the probability of falling in the real support
is $o(1)$. Let $K$ tend to infinity.

Under Theorem S, restrict the observed set to the band $\mathcal B$.
Its real support still has the same upper bound. In the fair suffix model
the conditional count tends to $\Pois(\lambda)$ there and any specified
$k$ parents in that band are simultaneously defective with probability
at most $n^{-k+o(1)}$. This suffices since $r=O(\log h)$ makes the real
support size $n^{o(1)}$. This argument discards all the other parents in
both experiments. It allows arbitrary dependence between their defects
and the real behavior on the band.

\topic{Deep suffixes}
Suppose $q/h\to\infty$ with $r=O(h/\log h)$. A uniformly chosen prefix
label satisfies
\[
                 \E(M_y/q-m)^2=m/q+o(1)
\]
on the reduced pool. Here is the justification at these larger depths.
For two distinct positions, the relative regular-tuple calculation (A2)
applies verbatim with $d=h-o(h)$, $v=2$ and no extra rows. Its estimates
in Appendices B and C for the normalized regular tuple average use
$d\le h$ and are independent of $T2^{-d}$. In particular the restored
low-order coefficients still cost at most $n^{-1+o(1)}$, the high-order
tail uses $P^b/(P)_b$ for $b\le d$, and the ordinary sieve bound uses
$\binom db\le\binom hb$. Thus the regular ordered pairs give
$\mu^2(1+O_D(e^{-DL^2}))$ for every fixed $D$. Irregular pairs form a
fraction at most $n^{-1-\zeta}$ for some $\zeta>0$. Dropping one required
hit bounds their contribution by $T^2 n^{-1-\zeta}/N$, at most
$n^{-\zeta}\mu^2$. The exact first moment is $\mu$, proving the claim.

Take a deterministic $\delta_h\downarrow0$ sufficiently slowly. With
probability tending to one the fraction of labels outside
$|M_y/q-m|\le\delta_h$ tends to zero, also on the original pool. On
these central labels $q(1-1/q)^{M_y}=(\lambda+o(1))/N$ uniformly. As in
the preceding proof, their defective count under fair suffixes tends to
$\Pois(\lambda)$, and any $k$ specified central parents are defective
with probability $O_k(N^{-k})$. This completes Theorem E.

\topic{Consequence for the depth}
For $r\sim c h/\log h$ with $0<c<\infty$,
\[
 \frac{\log\binom{P-d}{r}}{\log N}\longrightarrow\frac{c(C-1)}{\log2}.
\]
For $r=o(h/\log h)$ the ratio tends to zero. Taking a fixed integer
strictly above the limiting ratio proves that vanishing conditional
identity distance from the independent full-word law requires
$r\log h/h\to\infty$. When the ratio is below one, the lower bound
is $1-\exp(-\lambda)$.

\flag{This is a necessary condition for a comparison of \emph{identities}.
It gives no lower bound for the distance between the two laws of the
number of holes. The original Poisson and Gumbel limits require only that
aggregate comparison, after averaging the rows.}

\newpage
\heading{Beyond the direct single-cell degree}
The weighted form of (G1) gives a second choice in Theorems S and E,
\[
           \Gamma_C=6.15\min\{(C-1)/2,C/3,1\}.
\]
In the cubic case this permits $6.15$, even though a direct Poisson square
for a single label requires a coefficient strictly below $4/\log2<5.78$.
We give the changes for a positive limiting ratio. Take $a=.38$,
$\Lambda_i=D_i^2/(6.15\nu_i)$ and twenty steps, since
$6.15[(1+a)^2/2]^{20}<2.31$. As before suppress $i$ and use $\nu',D',s_0,p$
for the parent. We will no longer assume that $\E V$ is bounded during
the induction.

\topic{A lower bound for a single Charlier square}
Let $H_J(x)=\sqrt{J!/\eta^J}[v^J]e^{\eta v}(1-v)^x$ with mean
$\eta\asymp h^2/L$. If $\eta-x=(\sqrt{u}+o(1))\sqrt{\eta\Lambda}$,
$J=\lfloor b\Lambda\rfloor$ and $0<b<u/4$, then
\[
 H_J(x)^2\ge \exp\{[G(u,b,k)+o(1)]\Lambda\},\quad
 G(u,b,k)=b\left(1-\log b+\frac{2}{k}
    \sum_{l=1}^k\log\frac{\sqrt u+\sqrt{u-4lb/k}}2\right).
\]
Here $k$ is any fixed positive integer. Indeed the consecutive ratios of
the unnormalized coefficients, multiplied by their index, satisfy
$r_j=\eta-x+j-1-\eta(j-1)/r_{j-1}$, with $r_1=\eta-x$.
Induct using the decreasing larger root of $R^2-\sqrt u R+v=0$ at
$v=(j-1)/\Lambda$, first lowering $u$ by $o(1)$ to absorb the discrepancy.
This yields $r_j\ge\sqrt{\eta\Lambda}(R(v)-o(1))$.
Multiply these estimates and use Stirling with a right endpoint sum for
$\log R$ to get the formula.

\topic{Upper and lower split polynomials}
Take $J=\lfloor .296\Lambda\rfloor$ for the split polynomial $P(S,X)$,
since $6.15(1-a)^2/8<.296$. For a lower bound use, together with the parent
band of width $(c/4)\sqrt{\nu'}L^{1/4}$, the polynomial
\[
            P(S,X)^2\left[1-\frac{4(X-pS)^2}{c^2\nu L^{1/2}}\right].
\]
Where positive this forces the two child bands. Pointwise accuracy holds
there as before. Its fair mean is $1+o(1)$ uniformly, and its fair second
moment is at most $3^{2J+O(1)}$. To verify these bounds,
$\E_{\Fair}P^2(X-pS)^2=O(S)$ suffices, using the fourth moment inequality
for both $P$ and $(X-pS)P$. In the normalized basis of symmetric sign sums,
multiplication by $X-pS$ has diagonal $(1/2-p)S=O(\sqrt{SL})$ and
off-diagonal magnitudes $\sqrt{(j+1)(S-j)}/2$. This follows by adding or
removing one index. Hence the squared coefficient tail weighted by
$O(S(L+j+1))$ is $o(S)$ by the binomial tail with mean $Sb^2$ of the split
expansion. The full tilt has centered second moment $O(S)$.

\newpage
\heading{The two weighted comparisons}
Apply (G1) now with Charlier degree $D_0=\lfloor.128\Lambda\rfloor$ to
each positive even degree $\ell\le2J+2$ of either split polynomial.
Divide the label weight there by $H_{D_0}(S-\ell)$ with mean $\nu'$.
On the relevant bands $(D')^2/(\nu'\Lambda)=5.85603$ and
$G(5.85603,.128,4)>.6137$, uniformly after shifting by $\ell$.
The degree cost is at most $2.88\Lambda+8$.
Thus the combined Gram cost per unit $\Lambda$ is at most
\[
         5.85603/2+.592\log3-.6137<2.965 .
\]
The two comparisons between $Q_j$ and the empirical parent tilts
of widths $2c$ and $c/4$ give $\E|Q_j-1|=o(1)$ by induction.

\topic{Upper and lower polynomials for a neighbor}
Approximate $W$ by the Charlier square $P_W^2$ of degree
$J_W=\lfloor.223\Lambda\rfloor$ before squaring, since
$6.15a^2/4<.223$. Use the polynomials
\[
  B_+(Y)=P_W(Y)^2,\qquad
  B_-(Y)=P_W(Y)^2\left[1-\frac{(Y-\nu+aD)^2}{c^2\nu L^{1/2}}\right].
\]
The Poisson square comparison gives
$(1-o(1))B_-\le W\le(1+o(1))B_+$ on nonnegative integers. Off the band
the lower polynomial is nonpositive. Both comparison means $b_\pm$ equal
$1+o(1)$ by the centered second moment estimate in the proof of Theorem S.

For any polynomial of degree $J=O(L)$ with unit Poisson norm, the fourth
moment is at most $3^{2J}\exp(o(L))$ at these means. For the normalized
Charlier basis the fourfold product expectations, divided by
$\sqrt{\prod_{i=1}^4 j_i!}$, have generating function
\[
 \exp\left(\sum_{i<j}z_i z_j-\nu^{-1/2}\sum_{i<j<k} z_i z_j z_k
                   +\nu^{-1}\prod_i z_i\right).
\]
For the pair terms the coefficient multiplied by $\sqrt{\prod_i j_i!}$
is bounded by $(J+1)^6 3^{2J}$. Indeed each assignment of the six edge
multiplicities contributes a product over vertices of square roots of
trinomial coefficients. In convolution, lowering an index by $d$ costs at
most $J^{d/2}$ in normalization. Thus the remaining terms cost at most
$\exp(4J^{3/2}/\sqrt\nu+J^2/\nu)=1+o(1)$ by taking absolute coefficients.
Summing the polynomial expansion proves the bound for fourth moments.

Apply this to $P_W$ and $(Y-\nu+aD)P_W(Y)/\sqrt\nu$ after rescaling their
bounded norms. It follows that
\[
           \E_{\Pois(\nu)} B_\pm^2
               \le \exp\{(.446\log3+o(1))\Lambda\}.
\]
In particular the lower polynomial costs no extra exponential factor.

\newpage
\heading{Recovering the mean from the split}
Let $Z_\pm$ be the averages over neighboring labels of $B_\pm$ applied to
their clipped counts. Then
\[
             (1-o(1))Z_-\le Z_y\le (1+o(1))Z_+,
\]
because clipping does not affect membership of the band. With
$H=H_{\lfloor.994\Lambda\rfloor}$ of mean $\nu$, equation (1) of the
preceding note gives
\[
       \E H(X^*)^2(Z_\pm-b_\pm)^2
            \le h^{-1}\exp\{(.446\log3+o(1))\Lambda\}
                +O_A(e^{-AL^2}).
\]
Indeed the total degree costs $(2\cdot.994+4\cdot.223)\Lambda+4
=2.88\Lambda+4$. The distinct neighbors and the central cell are
independent in the comparison. The normalized square $H^2$ has mean
one there, the different-neighbor terms cancel exactly after centering,
and there are $h-O(L)$ directions.

\topic{A comparison that only needs the weighted variance}
On the band of $V$ the clipped $X^*$ equals $X$. Since
$G(6.15,.994,16)>2.5937$ and $V\le\exp\{(3.075+o(1))\Lambda\}$,
\[
          V(X)\le \exp\{(3.075-2.5937+o(1))\Lambda\}H(X^*)^2 .
\]
This holds everywhere by nonnegativity. Now
$3.075-2.5937+.446\log3<.972$ and $\limsup\Lambda/L\le1$.
Consequently
\[
                \E V(X)(Z_\pm-b_\pm)^2=o(1).
\]
Since $b_\pm=1+o(1)$, the two inequalities for $Z_y$ and
Cauchy--Schwarz give, writing $M=\E V(X)$,
\[
                \E V(X)|Z_y-1|\le o(1)M+o(1)\sqrt M .
\]
The split calculation above proved $\E VZ_y=\E Q_j\to1$ using only
the induction hypothesis at the parent. Hence
$|M-1|\le o(1)(1+M+\sqrt M)$, first bounding $M$ and then proving
$M\to1$. The last weighted error therefore tends to zero.
As in (S2), averaging the empirical split estimates over directions proves
the required $L^1$ concentration. The argument recovers the first moment
and the concentration together despite the degree limitation.

\flag{The conclusions apply over the same band as in Theorem S. The argument
still requires $m/q=O(\log h)$, so it leaves the comparison at $q=1$ open.}

\newpage
\heading{Following the same parents over time}
Under the hypotheses of Theorem S, fix $x_0\in\mathbb R$ and $b>0$. Use the
same actual prime rows at all times and fix the band $\mathcal B_0$ of
Theorem S at $x_0$. Write $M_y(x)$ for the count on the prefix at time
$\lfloor n(\log n+x)\rfloor$.

\flag{The original prime counts satisfy
\[
 \sup_{0\le t\le b}\left|
  \sum_{y\in\mathcal B_0}q(1-1/q)^{M_y(x_0+t)}-e^{-x_0-t}
                  \right| \ \xrightarrow{\ \PP\ }\ 0.
\]
Thus the same set of parent labels contributes the predicted intensity
through every fixed forward window on the $n$-column time scale.}

\topic{A bound for the added prime columns}
For fixed $t>0$, set $J_y=M_y(x_0+t)-M_y(x_0)$ and let $\nu_t$ be the
length of this new list divided by $N$. Then $\nu_t/q=t+O(1/n)$.
For a uniform label the clipped moment estimate (1) of the preceding note
applies at any fixed degree, on a reduced pool for this interval.
Indeed the list length is $\sim tn$ and its largest column prime is
$X=n^{1+o(1)}$ with $X/(tn)=O_t(h^2)$. In Appendix A subtract the two
prime number estimates at the endpoints, using the same possible exceptional
support and absorbing a polynomial factor in the error. The proportion
estimate (A1) has unchanged exponential saving since both endpoints and
the list size have the same log scale. In Appendix C the ordinary large
sieve costs $O_t(h^2)$ in place of $O(h)$ in the square sum, absorbed by
increasing the fixed cutoff $M_0$. The extension and clipping arguments
apply unchanged since $q=h^{O(1)}$ and $\nu_t\asymp q$.

Since $q\gg h/L$, the $2s$th centered moment $O_s(q^s)$ from the independent
Poisson comparison shows that the expected fraction of labels failing
$|J_y/q-t|\le h^{-1/4}$ is $O_D(h^{-D})$ for each fixed $D$, by taking
$s$ sufficiently large. The clipping threshold is far beyond this band.
On the original pool this fraction is $o_{\PP}(h^{-A})$ for every fixed
$A$ by Markov and the $o(1)$ probability of sampling the omitted prime.

\topic{Returning to the initial band}
The maximum initial weight on $\mathcal B_0$ is $h^{O(1)}/N$. Thus even
if the interval failures are concentrated on this band, their total weight
is $o_{\PP}(1)$. Elsewhere the ratio of the two weights is
$(1-1/q)^{J_y}=e^{-t}+o(1)$ uniformly. Theorem S proves the claim at fixed
$t$. A finite grid and monotonicity prove the uniform assertion.
This calculation controls the aggregate statistic of the actual prefix.
The last $r$ rows have yet to be compared with its prediction.

\newpage
\heading{The lower tail of the actual prime counts}
The split argument can be used with no fair completion at all. Set
\[
   \tau=\min\{(C-1)/2,C/3,1\},\qquad \Lambda=\tau L,\qquad
   u_0=\sqrt{6.15}.
\]
Take $d=h-O(L)$ actual prime rows, $1\le T/n\le h^{O(1)}$ and nominal
mean $\nu=T2^{-d}\ge h^\delta$ for some fixed $\delta>0$. Write $X_y$
for the count on these rows and $D_y=(\nu-X_y)/\sqrt{\nu\Lambda}$.

\flag{\textbf{Theorem M.} For each fixed $0<u\le u_0$, the fraction $F(u)$
of labels with $D_y\ge u$ satisfies
\[
    \frac{\log F(u)}{\Lambda}\xrightarrow{\ \PP\ }-\frac{u^2}{2},
    \qquad
    \frac{\log \E F(u)}{\Lambda}\longrightarrow-\frac{u^2}{2}.
\]
Here $\log0=-\infty$. This includes the full $h$ rows at
$T=\lfloor n(\log n+x)\rfloor$. The estimates give the exponent of the
fraction. They do not give its leading multiplicative constant.}

\topic{Tilts in a moving window}
Work first with the reduced pool. For any deterministic $D\ge0$ with
$\limsup D^2/(\nu\Lambda)\le6.15$, and fixed $c>0$, we have
\[
        \av_y V_{\nu,D,c}(X_y)\longrightarrow1
                          \quad\text{in } L^1. \tag{M1}
\]
Indeed use the proof of (S2) with the second choice of parameters,
starting at $(\nu,D)$ instead of $(qm,m)$. Nothing in the descent uses
the relation $D=m$. The level means are $2^i\nu$, the displacements
are $(1+.38)^iD$, and all the large-mean expansions remain valid.
In particular $O(L^{3/2}/\sqrt\nu+L^2/\nu)=o(1)$ bounds the errors
from the cubic Taylor terms and from replacing falling factorials at
degrees $O(L)$ on the bands. The same bound controls the fourth moment
generating function after the pair terms. For $D^2/(\nu\Lambda)\to0$
the direct two-label calculation applies, with $D=0$ following from
the second centered moment. This proves (M1) also along arbitrary
sequences by subsequences.

On this band
$\log f_{\nu,D}(X_y)=D^2/(2\nu)+o(\Lambda)$ uniformly.
Taking $D=u\sqrt{\nu\Lambda}+2\sqrt{\nu}\, L^{1/4}$ and $c=1$ places
the band entirely in the tail. This proves the two lower bounds.

\newpage
\heading{The endpoint needs a separate bound}
Cover any compact interval $[v,u_0]$ with $0<v<u_0$ by the bands in
(M1), centered at $D=w\sqrt{\nu\Lambda}$ with $v\le w\le u_0$.
There are $O(L^{1/4})$ centers and the expectation in (M1) is uniformly
bounded by the sequence formulation. The expected fraction in this
interval is therefore at most $\exp\{(-v^2/2+o(1))\Lambda\}$.
We must still bound the whole interval above $u_0$.

\topic{A coarse upper bound far down the tail}
Let $H_J$ denote the normalized Charlier polynomial used in the second
proof of Theorem S. The recurrence lower bound there holds unchanged
for $\eta-x\ge(\sqrt u-o(1))\sqrt{\eta\Lambda}$, since increasing the
deficit increases each positive ratio in the induction. In particular
$G(6.15,1.44,64)>3.0312$. Estimate (1) at degree $2\lfloor1.44\Lambda\rfloor$
gives $\E H_{\lfloor1.44\Lambda\rfloor}(X_y^*)^2=1+o(1)$ for a uniform
label. Thus the tail beyond $u_0$ has probability at most
$\exp\{(-3.0312+o(1))\Lambda\}$. This is insufficient at $u_0$, but
it proves the required upper bound at every fixed $v$ with $v^2/2<3.0312$,
including at the parent size used next.

\topic{Use an actual neighboring label}
Write $X=X_y$, $A=\{D_y\ge u_0\}$, $w=.38u_0$ and
$V=e^{3.075\Lambda}\ind_A$. Let $Y$ be the count differing from $X$
in one specified bit, $W=V_{\nu,w\sqrt{\nu\Lambda},1}$ as a function
of its argument, and $Z_y$ the mean of $W$ over all neighbors.
The last weighted variance argument for Theorem S applies to this $V$.
Indeed $G(6.15,.994,16)>2.5937$ holds on the entire event $A$ by the
same recurrence, and the weight vanishes elsewhere. We obtain
\[
       \E V|Z_y-1|\le o(1)\E V+o(1)\sqrt{\E V}. \tag{M2}
\]
It will suffice to bound $\E VZ_y=\E VW(Y)\le\exp(o(\Lambda))$.

On $A$ with $W(Y)>0$, write $S=X+Y$ and $U_p=(u_0+w)^2/2=5.85603$.
Then
\[
 S\le2\nu-(\sqrt{U_p}-o(1))\sqrt{2\nu\Lambda},
 \qquad Y-X\ge(u_0-w-o(1))\sqrt{\nu\Lambda}.
\]
The errors may be taken to be constant multiples of $L^{-1/4}$.
We may discard $S<2\nu-\nu^{2/3}$ at cost $O_B(h^{-B})$ for arbitrary
$B$ by (1) at a sufficiently high fixed even centered moment,
since $\nu\ge h^\delta$ and $VW(Y)$ is polynomially bounded.

\newpage
\heading{Charging a one-sided split}
Keep the parent interval from the preceding page, including its lower
cutoff, and let $F$ be its empirical fraction. By the coarse bound with
mean $2\nu$ and the band covering at the parent,
$\E F\le\exp\{(-2.928015+o(1))\Lambda\}$. The bound with an $o(1)$
in the standardized threshold follows by first using each strictly
smaller fixed threshold. Put $U_s=(u_0-w)^2/2=1.18203$ and
\[
 K_j=[z^j](1-z)^X(1+z)^Y,\qquad
 B_J=K_J^2/\binom SJ,\qquad J=\lfloor b\Lambda\rfloor,
 \quad 0<b<U_s/4.
\]
For fair signs $B_J$ has mean one, and its second moment is at most
$3^{2J}$. When $Y-X\ge(\sqrt{U_s}-o(1))\sqrt{S\Lambda}$, the recurrence
\[
   r_j=jK_j/K_{j-1}=(Y-X)-(j-1)(S-j+2)/r_{j-1},\qquad r_1=Y-X
\]
gives $B_J\ge\exp\{[G(U_s,b,k)+o(1)]\Lambda\}$.
Indeed $S-j+2\le S$ for $j\ge2$ and $\binom SJ\le S^J/J!$.
For any $\epsilon>0$ take $b$ close enough to $U_s/4$ from below and then
$k$ large enough to get $G>U_s/2-\epsilon$. The limiting right sums
integrate $\log((\sqrt{U_s}+\sqrt{U_s-4v})/2)$ from $0$ to $U_s/4$.
Substituting $z=\sqrt{1-4v/U_s}$ and using
$\int_0^1 z\log(1+z)\,dz=1/4$ gives the claimed limit.

\topic{The cost of sharing the prime}
Apply (G1) exactly as for the weighted split in Theorem S, using the
parent interval indicator in place of its tilt, and $B_J$ for the
split. It is orientation invariant. Since $b<.296$, the same degree
budget applies. The lower bound for $H_{\lfloor.128\Lambda\rfloor}(S-\ell)^2$
is $\exp\{(.6137+o(1))\Lambda\}$ or larger throughout this interval.
The factorial ratio is $1+o(1)$ by $S=2\nu+O(\nu^{2/3})$.
On good histories the expected absolute nonconstant contribution,
after integrating, is at most
\[
  \left[\exp\{(-3+.592\log3-.6137+o(1))\Lambda\}\E F\right]^{1/2}
          =o(e^{-2.928015\Lambda}).
\]
Use the original bounded event on failures of (G1). The constant term
costs $\E F$. Since $\sup W\le\exp\{(.444030+o(1))\Lambda\}$,
\[
    \E VW(Y)\le
      \exp\{[3.075+.444030-2.928015-.591015+\epsilon+o(1)]\Lambda\}.
\]
The four constants cancel. Letting $\epsilon\downarrow0$ and absorbing
(M2) gives $\E V\le\exp(o(\Lambda))$. This proves the endpoint bound.

\newpage
\heading{Transfer to the original rows}
The endpoint and interval upper estimates for $\E F(u)$ and Markov's
inequality give the empirical assertion on a reduced pool. The probability
of sampling the omitted prime is $o(1)$ on the original pool. For the
expectation, if there is an exceptional support, \emph{Holes}, Appendix A,
allows either of two distinct primes in it to be omitted. Panels avoiding
at least one of them contribute at most the sum of the two reduced
expectations. Sampling both costs $h^{-2(C-1)+o(1)}$, negligible because
$3.075\tau\le1.5375(C-1)<2(C-1)$. The lower bound follows from the
empirical assertion. This proves Theorem M.

\topic{A normal limit inside the moving band}
For $u\in(0,u_0]$ fix $D=u\sqrt{\nu\Lambda}$. Weight the actual labels
proportionally to $V_{\nu,D,c}(X_y)$ with fixed $c>0$. With probability
tending to one the weight sum is positive. The resulting law of
$Z_y=(X_y-\nu+D)/\sqrt\nu$ converges weakly in probability to the
standard normal.

Indeed fix real $t$ and put $D'=D-t\sqrt\nu$. On the band,
\[
 \log\frac{f_{\nu,D'}(X_y)}{f_{\nu,D}(X_y)}
       =t Z_y-t^2/2+o(1)
\]
uniformly by Taylor expansion and $\nu\ge h^\delta$.
The original band lies between the bands of $D'$ with constants $c/2$
and $2c$. Both have empirical tilted mass tending to one
by (M1), even at $u=u_0$. Thus the normalized moment generating
function tends to $e^{t^2/2}$ in probability. On every subsequence
pass to a further subsequence with almost sure convergence for all
rational $t$. Bounds at larger positive and negative rational
arguments give tightness and uniform integrability at intervening
arguments. Uniqueness of the moment generating function proves the claim.
Avoidance of the omitted prime transfers this assertion as well.

\flag{The normalization here includes the band restriction. Exponential
weights can magnify the contribution from its complement. The next
argument specifies precisely how much of that complement is controlled.}

\newpage
\heading{Which parents remain uncontrolled?}
At $T=\lfloor n(\log n+x)\rfloor$ take
\[
 r_*=\left\lceil\log_2\frac{m}{6.15\Lambda}\right\rceil,\qquad
 q=2^{r_*},\qquad \nu=qm,\qquad N=n/q,\qquad
 \Lambda=\min\{(C-1)/2,C/3,1\}L.
\]
Use the first $h-r_*$ actual rows, counts $M_y$, weights
$w_y=q(1-1/q)^{M_y}$, and
$D_y=(\nu-M_y)/\sqrt{\nu\Lambda}$. Put $u_0=\sqrt{6.15}$ as above.
The center of the contributing band in Theorem S is
$u=m/\sqrt{\nu\Lambda}$, with $3.075<u^2\le6.15$.

\flag{Let $\mathcal D=\{y:D_y>u_0+2L^{1/4}/\sqrt\Lambda\}$.
Then in the original prime prefix,
\[
       \sum_{y\notin\mathcal D}w_y\ \xrightarrow{\ \PP\ }\ e^{-x},
       \qquad
       |\mathcal D|/N=\exp\{(-3.075+o_{\PP}(1))\Lambda\}.
\]}

The upper estimate on the fraction follows from Theorem M. For its lower
estimate use the band with $D=u_0\sqrt{\nu\Lambda}+4\sqrt\nu L^{1/4}$,
$c=1$ in (M1). This strictly deeper band lies in $\mathcal D$.

For the weighted estimate, $w_y=(ne^{-m}/N)f_{\nu,m}(M_y)$. Write
$b=\sqrt\nu L^{1/4}$. The central band $|\nu-M_y-m|\le b$
lies outside $\mathcal D$ and has normalized tilted mass tending to
one by Theorem S. At $M_y\ge\nu$ the weight $f_{\nu,m}(M_y)$
is at most $\exp(-m/(2q))$. Cover the remaining values of $\nu-M_y$
outside $\mathcal D$ and outside the band by $O(L^{1/4})$ intervals
of radius $b/8$ centered at nonnegative $D'$ with
$|D'-m|\ge7b/8$ and $\limsup (D')^2/(\nu\Lambda)\le6.15$.
On such an interval,
\[
 \log\frac{f_{\nu,m}(M_y)}{f_{\nu,D'}(M_y)}
 \le-\frac{(D'-m)^2}{2\nu}+\frac{|D'-m|b}{8\nu}+o(1)
 \le-c_0\sqrt L
\]
for an absolute $c_0>0$. This follows by the quadratic Taylor expansion,
uniform since $\nu\asymp h^2/L$. Each comparison band has bounded
expected normalized mass by (M1) on the same reduced pool. Summation,
Markov and restoration of the omitted prime prove the claim.

\newpage
\heading{An exact test for the full law}
Let $W=\sum_{y\in\mathcal D}w_y$ and $\lambda=e^{-x}$. For $0<s<1$
write $H_k(s)$ for the expected value of $s$ to the power of the
missing count when the first $h-k$ rows are actual distinct primes
and the last $k$ use independent fair signs at every position.
Thus $H_0(s)=\E s^{U(T)}$. Put $B_k(s)=H_{k-1}(s)-H_k(s)$ and $t=1-s$.
Then
\[
 \boxed{\quad \E s^{U(T)}-e^{-t\lambda}
    =\sum_{k=1}^{r_*}B_k(s)
       -e^{-t\lambda}\E(1-e^{-t W})+o(1).\quad} \tag{11}
\]

\topic{A uniform comparison for the auxiliary rows}
Conditional on any prefix counts, the missing counts above distinct
parents are independent in the fair completion. Their total mean is
$J=\sum_y w_y$, and their total variance is at most $J$, since within a
parent the joint absence probability for two suffixes is
$(1-2/q)^{M_y}\le(1-1/q)^{2M_y}$. For $J>A$, Chebyshev bounds the
conditional generating function by $4/J+s^{J/2}$. The exponential
$e^{-tJ}$ is small as well when $A$ is large.

For $J\le A$ the generating function for a parent with $M$ positions is
\[
       \sum_{j=0}^q(-t)^j\binom qj (1-j/q)^M,\qquad 0^0=1.
\]
The terms are bounded in magnitude by $(tw_y)^j/j!$.
For $w_y\le\eta$ comparison through the linear term with $e^{-t w_y}$
costs $O_A(w_y^2)$, hence $O_A(A\eta)$ in total. For $w_y>\eta$
we have $M/q\le\log(q/\eta)$. At fixed $j$ the nonnegative coefficients
relative to $w_y^j/j!$ equal $1+O_j((1+\log(q/\eta))/q)$.
The summable majorant and at most $A/\eta$ such parents give a vanishing
error for fixed $A,\eta$. Products telescope at cost at most the sum
of errors. Let $q\to\infty$, then $\eta\downarrow0$, then $A\to\infty$.
This proves the comparison uniformly, with no tightness assumption on $J$.

The preceding page gives $J=\lambda+W+o_{\PP}(1)$, so bounded convergence
and telescoping yield (11). In particular $H_{r_*}(s)\le e^{-t\lambda}+o(1)$.
Only the auxiliary completion is evaluated by this calculation.

\newpage
\heading{What would complete the argument}
For each fixed $x$, the required condition is that the difference
\[
    \sum_{k=1}^{r_*}B_k(s)-e^{-(1-s)\lambda}
                           \E(1-e^{-(1-s)W})
\]
tend to zero for a dense set of $s$ in $(0,1)$.
This would imply $U(T)\Rightarrow\Pois(e^{-x})$. Indeed every subsequence
has a further subsequence with pointwise limits of its probabilities at
each nonnegative integer. The generating functions there converge for
$0<s<1$ by geometric domination. Equality on a dense set determines the
coefficients, whose Poisson limits sum to one. The converse follows by
bounded convergence in law. The event $T_*\le T$ is exactly $U(T)=0$,
so the Poisson conclusion would give the desired Gumbel limit as well.

\flag{The signed sum and the nonnegative term may cancel. Separate
convergence of each to zero is sufficient, and is stronger than the test.
No bound in this note proves the required cancellation. In particular
the estimated fraction of very sparse parents alone does not control
their weighted contribution.}

\topic{Proof dependencies}
The accompanying archive includes \emph{Missing words in the prime sign
table} (Tuomas Peronvuo, 1 January 2027, bundled in \texttt{prior/Prism\_Holes.pdf}). Its Sections 1--3 and Appendices A--C
provide regular tuples, clipped moments, extra-row signs and the packing
argument. Sections 8--9 and 13--19 and Appendices D--E give the polynomial
tests, neighbor estimates and original-pool transfer used earlier.
These are mathematical inputs to this note and are included for scrutiny.

The comparison by replacing the final rows develops the reduction in the
December Prism manuscript \emph{Full Coverage}, equation (17). The new
estimates specify the depth, bound the mass outside the exceptional
region and give an exponent for the size of that region. The identity
above is proved directly to specify the outstanding requirement.

\topic{Scope of the checks}
The scripts use directed rational bounds for the degree and exponent
inequalities. They also check finite entropy calculations, polynomial
recurrences, shifted split identities and generating functions. They do
not verify the arithmetic estimates or the limiting arguments. No
fixed-size enumeration is used to infer either limit.

\end{document}